\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Separating Stationary Angular Drift from Scalar and Electromagnetic Potentials by Causal Klein--Gordon Ramps},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\|#1\right\|_\infty}
\newcommand{\tri}{\mathcal T}
\title{Separating Stationary Angular Drift from Scalar and Electromagnetic Potentials by Causal Klein--Gordon Ramps}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{QCSR-D, Revision 4 \quad December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study a calibrated stationary cylinder with metric
$-dt^2+dx^2+R^2(d\phi-\Omega(x)dt)^2+dz^2$, an unknown shared continuous scalar mass shift $V$, and a fixed-gauge external one-form $A=\varphi(x)dt+\chi(x)d\phi$. An exact nonlinear bilinear Wronskian and phase-normalized characteristic kernel separate signed first and second coefficient primitives without any uniform modulus of continuity of $V$. The neutral ramp results give sharp continuous-noise shift risk $\min(1,\delta^{2/3})$; one charged angular sector can exactly confound geometric and electric drift, but both signed complex records of one charged cosine remove that alias and the need for a neutral reference, identifying $\Omega,\varphi,\chi,V$ exactly. For complete records the effective potential $W=\varphi+\Omega\chi$ has sharp risk $\min(1,(\delta/|q_e|)^{2/3})$, and the true temporal and azimuthal potentials have sharp risk $\min(1,(\delta/|q_e|)^{1/2})$. We then ask what survives when the records are replaced by $n$ predetermined common exact time tags. A derivative-free observation-variable Lipschitz estimate for both averaged scattering tails and the orthogonal complex nodal diagonal give sharp $n^{-2}$ sup-loss risks for $\Omega,W$ at fixed nonzero charge. For $\chi,\varphi$ we prove only the bracket between a lower bound $cn^{-2}$ and an upper bound $Cn^{-4/3}$; the lower bounds hold for every predetermined menu, and the upper bounds for a uniform menu. A legal oscillatory common scalar pair with double nodal zeros defeats a proposed second-order integrated remainder estimate under the primitive constraints: its centered difference is of order $h^4/r$, $h=L/n$, $r\asymp h^{2/3}$. It is not a same-record pair and has zero physical potential contrast; the full coupled nodal compatibility problem remains open. For continuous records a known constant azimuthal boost $v$ yields the sharp electric-field risk $\min(1,\max(\epsilon^{1/3},|v|\epsilon^{1/4}))$, $\epsilon=\delta/|q_e|$, with crossover $|v|\asymp\epsilon^{1/12}$. All results concern specified finite-energy causal drives in a fixed calibrated geometry, not general Einstein--Maxwell inversion or an experimental apparatus.
\end{abstract}

\section{Question and positioning}
A scalar wave in a stationary metric with angular drift has a first-order time coefficient after angular separation, in addition to a scalar effective potential. Can the geometric drift be distinguished from an otherwise unknown ordinary scalar potential through calibrated local waveforms, and what precision is fundamentally available when the waveform itself is noisy?

Hyperbolic inverse boundary problems recover coefficients from Dirichlet-to-Neumann (DN) operators, often subject to diffeomorphism or gauge equivalence \cite{eskin2006,eskin2010}. Stability of first-order coefficients from DN data has been studied, for example for a real spatial vector field in a non-self-adjoint wave equation \cite{bell2017}; this is not the imaginary temporal coefficient considered here. In a Fourier time convention $e^{-i\lambda t}$, our first angular mode produces the energy-dependent pencil
\[
 -w''+(\mu+V+R^{-2}-\Omega^2)w+2\lambda\Omega w=\lambda^2w.
\]
There is a substantial inverse spectral theory for such pencils, including reconstruction from Dirichlet spectra and norming constants \cite{hryniv2012}. Neither the appearance of this pencil nor inverse first-order coefficient recovery in general is claimed as new.

Our precise comparison is instead with the different observation and stability contracts of these results: for a fixed cylindrical geometry and two prescribed finite-energy drives we establish a signed negative-norm equivalence with no common continuity modulus for the scalar nuisance, and a matching sharp deterministic uniform-noise error law for the angular shift. The proof is self-contained, including the scalar two-primitive building block used in the axisymmetric channel.

The charged-probe extension asks a further physical question: whether the same metric effect can be mimicked by a genuine electrostatic field and which signed-channel data remove that ambiguity. We give exact indistinguishable worlds and a matching charge-dependent stability law in Section~\ref{charged}. Section~\ref{magnetic} removes the neutral reference and treats an independent azimuthal electromagnetic coefficient with its distinct physical stability law.

A further question is whether a finite common menu retains these physical distinctions without access to the full waveform. Section~\ref{finitetags} proves matching exact-tag risks for the two temporal coefficients and a nonmatching magnetic/electric bracket. Section~\ref{roughobstruction} isolates an integrated rough-scalar obstruction to transferring the sharper rate to the remaining potentials and states the unresolved full coupled equations. Section~\ref{observerfield} gives a separate sharp continuous-record field theorem in a known boosted frame.

There is an important distinction between exact and noisy information. For a time-invariant linear mode the causal ramp is $t_+$ on the observation horizon. Its second distributional derivative is the Dirac mass there. Consequently exact causal ramp response data encode the impulse response by two distributional derivatives (including the known direct front when appropriate), and hence the corresponding causal response operator for inputs on the same horizon. Fixed-ramp exact uniqueness is not categorically stronger than all DN uniqueness theorems. The point of the present result is the physical drive, the particular observation norm without differentiation of noisy records, and the uniform nonlinear stability and lower bound.

\section{Frozen physical model and statement}
\subsection{Prior and calibrated experiment}
Fix $L,R,\mu>0$, a calibrated angular coordinate $\phi$ of period $2\pi$, and a periodic axial coordinate $z$ of fixed period. On $0\le x\le L$ take
\begin{equation}\label{metric}
 g=-dt^2+dx^2+R^2(d\phi-\Omega(x)dt)^2+dz^2 .
\end{equation}
The real shift belongs to $C^2[0,L]$ with fixed uniform caps on its derivatives of orders zero, one and two, and $|R\Omega|<1$. It is zero on the two fixed collars $[0,l_-]$, $[L-l_+,L]$, where $l_-,l_+>0$ and $l_-+l_+<L$. The real scalar $V\in C[0,L]$ has a fixed sup cap and $\mu+V>0$. No derivative bound or common continuity modulus is imposed on $V$. It is shared across the two drives within a world but may vary between worlds. For lower bounds only, assume slack: $V=0$ combined with every sufficiently small collar-supported shift in the $C^2$ norm is admissible. All scales and caps are fixed; all constants below may depend on them.

We prescribe zero past and no incoming signal. Equivalently continue the shift by zero and the scalar potential continuously and boundedly past $L$ on a transparent half-line; the proof establishes causal independence of this continuation on the observation interval. The clock $t$ is proper at the inner collar, and the angular orientation is fixed. No coordinate or clock redefinition is allowed between worlds. The two actual boundary drives are $f(t)$ and $f(t)\cos\phi$, where $f(t)=0$ for $t<0$, $f(t)=t$ on $[0,2L]$, and a fixed smooth later taper yields compact support and $f\in H^1(\mathbb R)$.

\subsection{Minimal Klein--Gordon reduction and readout}
The metric block for the coordinates $t$ and $\phi$ has entries
$g_{tt}=-1+R^2\Omega^2$, $g_{t\phi}=-R^2\Omega$ and $g_{\phi\phi}=R^2$. Its inverse is
\[
 g^{tt}=-1,\qquad g^{t\phi}=-\Omega,\qquad
 g^{\phi\phi}=R^{-2}-\Omega^2,
 \qquad \det g=-R^2 .
\]
With $g^{xx}=g^{zz}=1$ and all other cross terms zero, the divergence definition
\[
 \Box_g=|g|^{-1/2}\partial_\alpha(|g|^{1/2}g^{\alpha\beta}\partial_\beta)
\]
gives, on $z$-independent fields,
\[
 \Box_g=-(\partial_t+\Omega\partial_\phi)^2+
 \partial_x^2+R^{-2}\partial_\phi^2.
\]
There is no $\Omega'$ term in this operator: only the constant $x$ row is differentiated in $x$. The minimally coupled equation $(\Box_g-\mu-V)\Phi=0$ for $\Phi=\operatorname{Re}(e^{im\phi}w(x,t))$ reduces exactly to
\begin{equation}\label{mode}
 w_{tt}-w_{xx}+2im\Omega w_t+
 (\mu+V+m^2/R^2-m^2\Omega^2)w=0.
\end{equation}
The axisymmetric mode $m=0$ is real; the cosine drive corresponds to $m=1$ with real boundary value $w(0,t)=f(t)$. The conjugate mode is the required reality partner, not another experiment.

The positive-$x$ unit normal is $\partial_x$; changing to the outward normal changes a known sign. In the second drive
$\Phi=\operatorname{Re}w\cos\phi-\operatorname{Im}w\sin\phi$.
Full-circle normalized projections of the normal derivative against cosine and sine therefore give $\operatorname{Re}w_x$ and $-\operatorname{Im}w_x$. The normalization divides by the squared harmonic norm ($\pi$ for either harmonic with angular measure $d\phi$); physical area and axial integration contribute fixed known factors. For the constant mode divide by $2\pi$ with the same area convention. Use residual records
\begin{equation}\label{residual}
 F_m(t)=w_x(0,t)+f'(t),\qquad 0\le t\le 2L,
\end{equation}
with the right value at zero. The known direct front is subtracted, not a derivative of any noisy output. The readout consists of $F_0$, $\operatorname{Re}F_1$, and $-\operatorname{Im}F_1$ (including known calibration). Continuity and the physical finite-energy solution are established below.

\subsection{Main result}
For two worlds label the contrast primitives by
\begin{equation}\label{prim}
 P(y)=\int_0^y(\Omega_1-\Omega_2)(x)\dd x,\qquad
 H(y)=\int_0^y(y-x)(V_1-V_2)(x)\dd x .
\end{equation}
The integrands are signed. Let $D_m(y)=(F_{m,1}-F_{m,2})(2y)$, $0\le y\le L$, where the first subscript denotes mode and the second world. All sup norms of coefficients or primitives are on $[0,L]$ and of records on the full corresponding observation intervals.

\begin{theorem}[Uniform waveform comparison and sharp shift risk]\label{main}
There exist fixed positive constants $c,C$ such that for any two admissible worlds
\begin{equation}\label{equiv}
 c(\norm P+\norm H)\le
 \max\{\norm{D_0},\norm{D_1}\}\le C(\norm P+\norm H).
\end{equation}
In particular the two prescribed drives and three real traces identify $\Omega,V$ exactly. If the three calibrated real residual traces have arbitrary additive sup errors bounded by $\delta$, let
\[
 \mathcal R_\Omega(\delta)=\inf_{\widehat\Omega}
 \sup_{(\Omega,V),\,\max_j\norm{e_j}\le\delta}
 \norm{\widehat\Omega(\mathcal Y(\Omega,V)+e)-\Omega},
\]
where $\mathcal Y$ is the real record triple above, and the infimum is over deterministic estimators on full waveforms. Then under slack there exist fixed $0<c_*\le C_*<\infty$ with
\begin{equation}\label{risk}
 c_*\min\{1,\delta^{2/3}\}\le \mathcal R_\Omega(\delta)
 \le C_*\min\{1,\delta^{2/3}\},\qquad \delta\ge0.
\end{equation}
The upper bound and exact injectivity require no slack or additional shift smallness. No noisy pointwise stability for the rough nuisance is asserted.
\end{theorem}

\section{Phase-normalized causal kernel}
We prove a common construction for both modes. In the first angular mode write
\[
 a=i\Omega,\qquad q=\mu+V+R^{-2},\qquad b=q+a^2,\qquad c=q+a'.
\]
For the axisymmetric mode take $a=0$, $q=\mu+V$; more generally the same construction applies to any continuous real sup-bounded $q$ in that mode. The relevant operator is
$\mathcal L=\partial_t^2-\partial_x^2+2a\partial_t+b$,
with bounded $C^2$ jets of imaginary $a$, and continuous bounded $q$.
Throughout the proof bounds are uniform over these caps and the fixed horizon; no constant uses a derivative or continuity modulus of $q$.

\subsection{Front and Goursat equation}
Introduce only as a proof device the auxiliary impulse distribution
\[
 G(x,t)=A(x)\delta_0(t-x)+\mathbf 1_{t\ge x}B(x,t),
 \qquad A(x)=\exp\left(-\int_0^x a(r)\dd r\right).
\]
In applying $\mathcal L$ to the front the $\delta''$ terms cancel; the $\delta'$ coefficient $2(A'+aA)$ vanishes. The remaining $\delta$ coefficient is $bA-A''=cA$ since $A''=(a^2-a')A$. The step tail contributes $2(B_t+B_x+aB)$ on the front. Thus the front datum is
\[
 B(x,x)=A(x)d_0(x),\quad d_0(x)=-\tfrac12\int_0^x c(r)\dd r,
 \qquad B(0,t)=0.
\]
For $u=(t+x)/2$, $v=(t-x)/2$, set
$K(u,v)=B(u-v,u+v)=A(u-v)T(u,v)$.
The tail equation is $K_{uv}+a(K_u+K_v)+bK=0$.
Using $A_u=-aA$, $A_v=aA$, $A_{uv}=(a'-a^2)A$, where the coefficient arguments are $u-v$, yields exactly
\begin{equation}\label{goursat}
 T_{uv}+2a(u-v)T_u+c(u-v)T=0,\qquad
 T(u,0)=d_0(u),\quad T(v,v)=0 .
\end{equation}
The characteristic triangle is $\tri=\{0\le v\le u\le L\}$. The same construction works on larger bounded triangles as needed to define the causal continuation.

\subsection{Existence and full first-partial control}
Define
\[
 J=T_u,\qquad M(u,v)=\exp\left(-2\int_{u-v}^u a(r)\dd r\right),
 \qquad E(u;v,\beta)=M(u,v)/M(u,\beta).
\]
Integrating the fixed-$u$ equation for $J_v$ in \eqref{goursat} gives
\begin{align}
 J(u,v)&=-\tfrac12M(u,v)c(u)-
 \int_0^v E(u;v,\beta)c(u-\beta)T(u,\beta)\dd\beta,\label{J}\\
 T(u,v)&=\int_v^u J(\alpha,v)\dd\alpha.\label{T}
\end{align}
Insert \eqref{T} into \eqref{J}. This is a single linear integral equation for continuous $J$ on the closed triangle. Since $|M|=|E|=1$, its homogeneous operator $\mathcal V$ obeys
\[
 |(\mathcal V J)(u,v)|\le \norm c L\int_0^v
 \sup_{\beta\le\alpha\le L}|J(\alpha,\beta)|\dd\beta.
\]
Its $n$th power has sup norm at most $(\norm c L^2)^n/n!$. The Neumann series converges uniformly; iterating the homogeneous equation gives uniqueness. This supplies uniform bounds for $J,T$. Moreover
\begin{align}
 T_u&=J, & J_v&=-2a(u-v)J-c(u-v)T,\
 T_v(u,v)&=-J(v,v)+\int_v^u J_v(\alpha,v)\dd\alpha.\label{Tv}
\end{align}
Thus $T$, both first partials and the mixed partial $T_{uv}=J_v$ are continuous and uniformly bounded on the closed triangle, with edge derivatives interpreted one-sided. The corresponding $K$ partials follow by multiplication by $A(u-v)$. All converge uniformly under uniform convergence of $a,c$: the difference equation has forcing converging to zero and the same uniformly bounded inverse; then the derivative formulas give convergence.

The phase derivatives needed subsequently are
\begin{align}
 M_u&=-2[a(u)-a(u-v)]M,\qquad M_v=-2a(u-v)M,\\
 E_u&=M_u(u,v)/M(u,\beta)-E M_u(u,\beta)/M(u,\beta),\\
 E_\beta&=2a(u-\beta)E .
\end{align}
In particular the diagonal derivative of $M(v,v)$ is $-2a(v)M(v,v)$. These expressions are uniformly bounded and converge uniformly under the same coefficient convergence.

\subsection{Pure derivatives and explicit regular remainders}
Temporarily assume smooth coefficients. Differentiation of \eqref{J} in $u$ gives the uncontrolled boundary term $-M(u,v)c'(u)/2$ and the singular integral $-\int_0^v E c'(u-\beta)T\dd\beta$. Exactly,
\[
 -\int_0^v E c'(u-\beta)T\dd\beta
 =[EcT]_0^v-\int_0^v c(E_\beta T+ET_v)\dd\beta,
\]
where $c=c(u-\beta)$, $T=T(u,\beta)$ and the $E$ arguments are as in \eqref{J}. The lower boundary of this bracket is retained. Hence
\begin{align}
 T_{uu}&=-\tfrac12M(u,v)c'(u)+R_u(u,v),\
 R_u&=-\tfrac12M_u c(u)+[EcT]_0^v\notag\\
 &\quad-\int_0^v c(E_uT+ET_u+E_\beta T+ET_v)\dd\beta.\label{Ru}
\end{align}
For the other pure derivative \eqref{Tv} yields, with the full diagonal chain rule,
\begin{align}
 T_{vv}&=-J_u(v,v)-2J_v(v,v)+\int_v^u J_{vv}(\alpha,v)\dd\alpha,\
 J_{vv}(\alpha,v)&=2a'(\alpha-v)J-2a(\alpha-v)J_v\notag\\
 &\quad+c'(\alpha-v)T-c(\alpha-v)T_v.
\end{align}
One occurrence of $J_v(v,v)$ comes from differentiating the diagonal and the other from the moving lower limit. Integrate the $c'$ term:
\[
 \int_v^u c'(\alpha-v)T(\alpha,v)\dd\alpha
 =[c(\alpha-v)T(\alpha,v)]_v^u
 -\int_v^u c(\alpha-v)J(\alpha,v)\dd\alpha.
\]
The lower term vanishes because $T(v,v)=0$, not because $c(0)=0$. Thus
\begin{align}
 T_{vv}&=\tfrac12M(v,v)c'(v)+R_v(u,v),\
 R_v&=-R_u(v,v)-2J_v(v,v)+[cT]_v^u\notag\\
 &\quad+\int_v^u(2a'J-2aJ_v-cT_v-cJ)\dd\alpha,\label{Rv}
\end{align}
with spatial coefficient arguments $\alpha-v$ in the last line. The two remainders \eqref{Ru}--\eqref{Rv} contain only bounded terms based on first partials, phase derivatives, and the fixed jets of $a$. In particular they converge uniformly when $a$ converges in $C^2$ and $q$ uniformly. Multiplying by $A$ gives
\begin{align}
 K_{uu}&=-\tfrac12 A(u-v)M(u,v)c'(u)+\widetilde R_u,\
 K_{vv}&=\tfrac12 A(u-v)M(v,v)c'(v)+\widetilde R_v,\label{Kpure}
\end{align}
where $\widetilde R_u=A R_u+2A_uT_u+A_{uu}T$ and
$\widetilde R_v=A R_v+2A_vT_v+A_{vv}T$. The mixed derivative is bounded from the tail equation. This is not a uniform bound on the raw pure derivatives: for instance at $v=0$ the first displayed singular term need not be bounded uniformly. The key is to average exactly before taking the rough limit.

\subsection{Physical solution and boundary trace}
The causal convolution $w=G*f$ gives, for $t\ge x$,
\begin{equation}\label{solution}
 w(x,t)=A(x)f(t-x)+\int_x^t B(x,\tau)f(t-\tau)\dd\tau,
\end{equation}
and zero otherwise. The front and characteristic equations prove the distributional PDE for smooth coefficients, and uniform first-partial convergence under smooth approximation proves it for continuous $q$. The support at each time is $x\le t$. Bounded first partials of the tail, the continuous front $f(0)=0$, and $f\in H^1$ give finite local first-derivative energy on bounded time intervals, with finite periodic angular and axial volume and fixed smooth mode dependence. The zero-boundary difference of two solutions with the same coefficients has auxiliary positive energy
\[
 \mathcal E(t)=\tfrac12\int_0^\infty
 (|w_t|^2+|w_x|^2+\kappa|w|^2)\dd x,\qquad\kappa>0.
\]
The real contribution of $2aw_t$ to its time derivative is zero because $a$ is imaginary. The remaining term, $\operatorname{Re}\int(\kappa-b)w\overline{w_t}\dd x$, is bounded by a fixed multiple of $\mathcal E$; boundary fluxes vanish for homogeneous boundary data and causal support. Gronwall with zero past proves uniqueness (the energy identity extends by approximation). This justifies the zero-past no-incoming solution, not an impulsive physical experiment.

At $x=0$, $A(0)=1$, $A'(0)=0$ by the collar, and the moving lower-limit term $-B(0,0)f(t)$ vanishes. From \eqref{solution},
\begin{equation}\label{F}
 F(t)=\int_0^t B_x(0,\tau)f(t-\tau)\dd\tau
\end{equation}
is continuous with right value zero at $t=0$. In the scalar mode the same formula holds with $A=1$.

\section{Exact bilinear identity and averaged kernel estimates}
\subsection{Two-world causal Wronskian}
First assume smooth coefficients. With $G_1,G_2$ the respective kernels of Section 3, define the bilinear time-convolution Wronskian
\[
 W=G_{1,x}*G_2-G_1*G_{2,x}.
\]
Convolution is well defined on bounded time intervals by causal support; it is not a product of distributions or a Hermitian pairing. The spatial cross terms cancel and $G_{j,xx}=G_{j,tt}+2a_jG_{j,t}+b_jG_j$ yields
\begin{equation}\label{W}
 W_x=2(a_1-a_2)\partial_t(G_1*G_2)+(b_1-b_2)G_1*G_2 .
\end{equation}
The second time derivatives cancel by commutation with convolution. At $x=0$, $G_j=\delta_0$, so $W(0)*f=F_{1,1}-F_{1,2}$ in the angular case. At any terminal $X>L$ the convolution $W(X)*f$ is supported in $t\ge2X$ and hence vanishes in a neighborhood of the observation interval. Integrate \eqref{W} from $0$ to $X$, convolve with $f$, and transfer the time derivative to the known input $f'$. At $t=2y$ put
\[
 N(y,x)=(G_1*G_2*f)(x,2y),\qquad
 M_0(y,x)=(G_1*G_2*f')(x,2y),\qquad 0\le x\le y\le L .
\]
Since $a_j=i\Omega_j$ and $b_1-b_2=V_1-V_2-(\Omega_1+\Omega_2)(\Omega_1-\Omega_2)$, the angular contrast satisfies
\begin{align}
 D_1(y)&=-\int_0^y\big[(\Omega_1-\Omega_2)(x)S(y,x)
                      +(V_1-V_2)(x)N(y,x)\big]\dd x,\label{D1}\\
 S(y,x)&=2iM_0(y,x)-(\Omega_1+\Omega_2)(x)N(y,x).\label{S}
\end{align}
The real quadratic drift term is included exactly. The minus sign comes from the zero terminal convolution. The step in $f'$ has no Dirac mass (the ramp is continuous), and its convention on the single diagonal point is immaterial for integration in $x$. Values of $M_0$ on the diagonal in the following proof refer to its interior continuous extension on the triangle, not a claim that the step outside the triangle is continuous.

\subsection{Both scattering tails and diagonal data}
At fixed $y$ write $d=y-x$, $s=2d$, $C_0(x)=A_1(x)A_2(x)$, and
\[
 K_j^\theta=K_j(x+d\theta,d\theta),\qquad
 U(\theta)=A_1(x)K_2^\theta+A_2(x)K_1^\theta,qquad
 Z(\theta,\eta)=K_1^\theta K_2^\eta,
\]
where $\Sigma=\{\theta,\eta\ge0:\theta+\eta\le1\}$. The delta--delta part of $N$ is $sC_0$. In excess times above $2x$, the two single-tail terms integrate
$(s-r)[A_1 B_2(x,x+r)+A_2 B_1(x,x+r)]$ over $0\le r\le s$. The double-tail component integrates
$(s-r-r')B_1(x,x+r)B_2(x,x+r')$ over the simplex of nonnegative $r,r'$ with $r+r'\le s$. Scaling $r=s\theta,r'=s\eta$ and replacing the ramp by its derivative for $M_0$ gives
\begin{align}
 N &=sC_0+s^2\int_0^1(1-\theta)U(\theta)\dd\theta
      +s^3\int_\Sigma(1-\theta-\eta)Z(\theta,\eta)\dd\theta\dd\eta,\label{N}\\
 M_0&=C_0+s\int_0^1 U(\theta)\dd\theta
      +s^2\int_\Sigma Z(\theta,\eta)\dd\theta\dd\eta.\label{M0}
\end{align}
In particular both single-tail phase factors and the product tail are present. The integration domains are fixed, and at fixed $y$,
\[
 \partial_x K_j^\theta=\mathcal D_\theta K_j,qquad
 \mathcal D_\theta=(1-\theta)\partial_u-\theta\partial_v .
\]
First derivatives in $x$ of \eqref{N}--\eqref{M0} therefore use only bounded $A,A',K,K_u,K_v$. These formulas extend continuously to $x=y$ and give
\begin{equation}\label{diagonal}
 N(y,y)=0,\qquad N_x(y,y)=-2C_0(y),\qquad M_0(y,y)=C_0(y).
\end{equation}

\subsection{Rough-coefficient cancellation in the second derivative of the ramp average}
The remaining issue for the continuous-record argument is a uniform $N_{xx}$ bound; no second derivative of $M_0$ is needed in that argument. Section~\ref{finitetags} will establish additional averaged step-kernel estimates for exact finite tags. For smooth coefficients \eqref{Kpure} implies
\begin{align}
 (K_j^\theta)_{xx}
 &=-\tfrac12(1-\theta)^2 A_j(x)M_j(u,v)c_j'(x+d\theta)\notag\\
 &\quad+\tfrac12\theta^2 A_j(x)M_j(v,v)c_j'(d\theta)+R_j^\theta,
 \label{sing}
\end{align}
where $(u,v)=(x+d\theta,d\theta)$ and
$R_j^\theta=(1-\theta)^2\widetilde R_u-2\theta(1-\theta)K_{uv}
+\theta^2\widetilde R_v$ with world-$j$ quantities at $(u,v)$.
All these remainders are uniformly bounded. Differentiation of the exterior phases in the single-tail terms adds only bounded contributions.

Consider the potentially singular terms in the single-tail integral of \eqref{N}. Their weights, apart from signs and factors $1/2$, are
\[
 (1-\theta)^3 A_{3-j}(x)A_j(x)M_j(u,v),\qquad
 (1-\theta)\theta^2 A_{3-j}(x)A_j(x)M_j(v,v).
\]
For the double-tail integral, hold $\eta$ fixed for the derivative of the first tail and use the corresponding weights
\[
 (1-\theta-\eta)(1-\theta)^2 A_1(x)M_1(u,v)K_2^\eta,\qquad
 (1-\theta-\eta)\theta^2 A_1(x)M_1(v,v)K_2^\eta.
\]
For the second tail exchange $\theta,\eta$ and the world labels. Cross products of first derivatives are bounded without cancellation. In each case the other-world factor is independent of the differentiated angle. The weights $W_\theta$ in these four types (write $W_\theta$ for a weight, not its derivative) and their angle derivatives $\partial_\theta W_\theta$ are uniformly bounded: differentiating $M$ along the angle costs at most $d(|M_u|+|M_v|)$, also when $M$ is evaluated on its diagonal.

For $d>0$, $r=x$ or $0$ and $B_*=1$ or $1-\eta$, the exact identity is
\begin{equation}\label{angleIBP}
 \int_0^{B_*} W_\theta c_j'(r+d\theta)\dd\theta
 =\frac{[W_\theta c_j(r+d\theta)]_0^{B_*}
 -\int_0^{B_*}(\partial_\theta W_\theta)c_j(r+d\theta)\dd\theta}{d}.
\end{equation}
The upper endpoint vanishes by its ramp weight. Crucially the lower-axis endpoint of the first singular term does not vanish in general: the single-tail weight at zero is $A_{3-j}(x)A_j(x)M_j(x,0)=C_0(x)$, and the double-tail weight for a first-tail derivative is $(1-\eta)A_1(x)K_2^\eta$ because $M_1(x,0)=1$. These multiply $-c_j(x)$ in the lower bracket; the other singular term has a factor $\theta^2$ and vanishes there. For a degenerate slice $B_*=0$, the bracket and integral are both zero. The bound is $O(d^{-1})$ uniformly in the slice, without division by slice length. Multiplying by the single-tail factor $s^2$ or double-tail factor $s^3$ yields respectively $O(d)$ and $O(d^2)$, including that nonzero lower contribution. Differentiating the prefactors produces only first-partial or zeroth-order terms; the front $sC_0$ has a bounded second derivative. Thus $N_{xx}$ is uniformly bounded despite an arbitrary $c'$ in the approximations. This averaging, rather than any pointwise bound on \eqref{sing}, is the crucial estimate.

\subsection{The closed triangle and rough limit}
For the actual rough world extend $a$ in $C^2$ (zero on the end collars) and $q$ continuously to a larger compact interval and approximate by smooth imaginary $a_n$ in $C^2$ and smooth $q_n$ uniformly. The approximating $a_n$ can be zero on slightly smaller collars. These auxiliary approximations need not be elements of the physical prior. Their bounds depend only on the prescribed caps; convergence for each fixed continuous $q$ needs no common modulus across worlds. In particular $c_n=q_n+a_n'$ converges uniformly.

Equations \eqref{J}--\eqref{Tv} give uniform convergence of the tails and first partials; the explicit remainders \eqref{Ru}--\eqref{Kpure} converge uniformly since all their regular factors do. For $d>0$ replace every occurrence of $c_n'$ in the differentiated averages by \eqref{angleIBP} before passing to the limit. The weight and its angle derivative converge uniformly by the phase and first-partial formulas. Since $s^2/d=4d$ and $s^3/d=8d^2$, the resulting singular contributions converge uniformly for $d\ge\epsilon>0$ and vanish uniformly as $d\downarrow0$. The regular differentiated terms converge uniformly on the full closed triangle. In particular at the diagonal,
\[
 N_{xx}(y,y)=-4C_0'(y)+4[A_1(y)K_2(y,0)+A_2(y)K_1(y,0)] .
\]
This follows from the front and the twice-differentiated $s^2$ prefactor; the double-tail terms and the averaged singular remainders vanish there. Hence $N_n,N_{n,x},N_{n,xx}$ all converge uniformly on $0\le x\le y\le L$. Passing the two fundamental-theorem-of-calculus identities along $x$ for each fixed $y$ to the limit proves that the actual $N$ has continuous first and second $x$ derivatives, one-sided at the edges. For $M_0$ only the first derivative is needed and converges directly by \eqref{M0}. At $y=0$ only the corner values enter the identity.

Equation \eqref{D1} also passes to these limits by \eqref{F}, \eqref{N} and \eqref{M0}. All coefficient arguments in an angular evaluation have $u=x+d\theta\le y$, $v\le u$; the nested variables in \eqref{J}--\eqref{T} satisfy $\beta\le\alpha\le u$, and all their spatial differences are nonnegative and at most $y$. The phase $A(x)$ itself uses only $[0,x]$. Thus the integrated contrast uses no exterior coefficients, including at $y=L$. For absolute records, \eqref{F} uses $u=v=\tau/2\le L$ and the same nested-argument property. The actual observed traces are independent of the transparent continuation. We have proved, for the continuous nuisance and on the full triangle,
\begin{equation}\label{bounds}
 |N|+|N_x|+|N_{xx}|+|M_0|+|(M_0)_x|\le C
\end{equation}
together with \eqref{diagonal}; no uncontrolled derivatives have been taken of the rough raw tail.

\section{Scalar building block and signed comparison}
\begin{lemma}[Scalar two-primitive estimate]\label{scalar}
Let $p,q$ be real continuous potentials on $[0,L]$, each bounded by $Q$. Use the causal scalar equations with potentials $q$ and $p$, with the same ramp and residual convention. Put
\[
 H_{qp}(y)=\int_0^y(y-x)(q-p)(x)\dd x.
\]
Then
\[
 c_R\norm{H_{qp}}\le\norm{F(q)-F(p)}
                      \le C_R\norm{H_{qp}},
\]
with positive constants depending only on $Q,L$.
\end{lemma}
\begin{proof}
This is the scalar two-potential building block, here proved as the zero-$a$ specialization of the completed causal construction. In that case $A=M=E=1$, $c=q$ (or $p$) and both front and tail boundary data are those of the scalar equation. Equations \eqref{J}--\eqref{T} are equivalently
\[
 K(u,v)=-\tfrac12\int_v^u q(r)\dd r-
 \int_v^u\int_0^v q(\alpha-\beta)K(\alpha,\beta)\dd\beta\dd\alpha
\]
and likewise for $p$. Thus all first-partial bounds, the second averaged derivative cancellation and closed-triangle limit apply to arbitrary continuous $p,q$ solely under $Q$. In \eqref{W} the temporal contrast vanishes, and $b_1-b_2=q-p$. The scalar waveform difference at $2y$ is exactly
\[
 D_{qp}(y)=-\int_0^y(q-p)(x)N(y,x)\dd x.
\]
Here $N(y,y)=0$, $N_x(y,y)=-2$, and $N_{xx}$ is uniformly bounded by the proved average estimates with unit phases. Integrating twice with the anchored zeros $H_{qp}(0)=H_{qp}'(0)=0$ gives
\begin{equation}\label{scalarid}
 D_{qp}(y)=-2H_{qp}(y)-\int_0^y H_{qp}(x)N_{xx}(y,x)\dd x .
\end{equation}
The $H_{qp}'$ term at $y$ vanishes by $N(y,y)=0$; the term containing $N_x(y,y)$ does not. Taking absolute values proves the upper bound. For the lower, $2|H_{qp}(y)|\le \norm{D_{qp}}+C\int_0^y|H_{qp}(x)|\dd x$ and integral Gronwall yield the desired uniform inverse bound. The proof uses no positivity, smallness, or derivative premise on the scalar potentials.
\end{proof}

Apply Lemma~\ref{scalar} to the actual $m=0$ potentials $\mu+V_j$. Their contrast primitive is precisely $H$ in \eqref{prim}, and hence
\begin{equation}\label{D0}
 c_R\norm H\le\norm{D_0}\le C_R\norm H.
\end{equation}
In the angular case $S_x$ is uniformly bounded by \eqref{S}, \eqref{bounds} and the shift jet caps. Its diagonal is $S(y,y)=2iC_0(y)$ and
\[
 C_0(y)=\exp\left(-i\int_0^y(\Omega_1+\Omega_2)(x)\dd x\right),
 \qquad |C_0(y)|=1.
\]
Integrate \eqref{D1} once against $P'=\Omega_1-\Omega_2$ and twice against $H''=V_1-V_2$. The anchored terms at zero vanish because $P(0)=H(0)=H'(0)=0$. At $x=y$ the shift term is $2i C_0 P$, while the scalar boundary term is $-H N_x=2C_0 H$ (the $H'N$ term vanishes). The exact signed identity is therefore
\begin{align}
 D_1(y)&=-2iC_0(y)P(y)-2C_0(y)H(y)\notag\\
 &\quad+\int_0^y P(x)S_x(y,x)\dd x
          -\int_0^y H(x)N_{xx}(y,x)\dd x.\label{signed}
\end{align}
In the zero-shift limit its scalar diagonal sign agrees with \eqref{scalarid}. The uniform bounds give
$\norm{D_1}\le C(\norm P+\norm H)$, proving half of \eqref{equiv} with \eqref{D0}. Conversely, using $|C_0|=1$,
\[
 |P(y)|\le \tfrac12[\norm{D_1}+(2+L\sup|N_{xx}|)\norm H]
               +\tfrac12\sup|S_x|\int_0^y |P(x)|\dd x .
\]
By \eqref{D0} and Gronwall we obtain $\norm P\le C\max(\norm{D_0},\norm{D_1})$. This proves \eqref{equiv}. No phase unwrapping or small accumulated shift enters; no bound on the pointwise difference $V_1-V_2$ beyond the original prior enters the inverse argument. When both records agree, $P=H=0$ and differentiation of the exact primitives identifies the continuous coefficients on the closed shell. No extra channel has been used.

\section{The sharp deterministic shift error}
\subsection{Upper bound}
Given any feasible noisy record, take an arbitrary compatible admissible world (for infeasible records the output can be arbitrary). If two worlds are compatible with the same record, the real trace distances are at most $2\delta$ and the complex distance at most $2\sqrt2\delta$. By \eqref{equiv}, their primitive contrast obeys $\norm P\le C\delta$.

Write $g=P'$ and let $K_{\mathrm{sh}}$ denote the fixed second-derivative cap of the individual shift, so $\norm{g''}\le2K_{\mathrm{sh}}$. For $x$ outside the collars and $h$ smaller than both collar widths, integrate Taylor's formula for $g$ to obtain
\begin{equation}\label{interp}
 \left|g(x)-\frac{P(x+h)-P(x-h)}{2h}\right|
 \le \tfrac16h^2\norm{g''}.
\end{equation}
The symmetric increment cancels the linear term and the integrated remainder gives $h^2/6$. Its absolute value is bounded by $\norm P/h$. Inside the collars $g=0$. Choose $h$ proportional to $\delta^{1/3}$ in fixed units for sufficiently small positive $\delta$, so $\norm g\le C\delta^{2/3}$. At zero noise use exact identification, and at larger errors use the prior sup cap, adjusting constants for the intermediate range. Any compatible-element selector attains this bound. The assertion is information-theoretic; no compactness of the nuisance prior, computational implementation, or differentiation of measured noise is required.

\subsection{Matching legal lower pair}
Fix an interior point $x_*$ strictly between the collars and a nonconstant real $\psi\in C_c^\infty(-1,1)$. Compare
\[
 (\Omega_1,V_1)=(\gamma h^2\psi'((x-x_*)/h),0),
 \qquad (\Omega_2,V_2)=(0,0).
\]
For $0<h\le h_0$ choose $h_0$ so the support lies in the free interior and $\gamma>0$ fixed sufficiently small. The shift jets have bounds $\gamma h^2\norm{\psi'}$, $\gamma h\norm{\psi''}$ and $\gamma\norm{\psi'''}$. Slack and $|R\Omega_1|<1$ hold for both worlds. Their shift separation is $\gamma h^2\norm{\psi'}>0$, and the exactly anchored primitive is
\[
 P(y)=\gamma h^3\psi((y-x_*)/h),\qquad H=0 .
\]
It is zero again beyond the support. Both axisymmetric records agree exactly. The full angular waveform distance is at most $C\gamma h^3\norm\psi$ by \eqref{equiv}, including the real quadratic shift term and both scattering tails. There is no unproved Born error. Take $h=\min(h_0,k\delta^{1/3})$ for sufficiently small fixed $k>0$; for every $\delta>0$, all three real record distances are then at most $2\delta$. Their common midpoint is compatible with both worlds. The triangle inequality forces at least half the above separation as worst-case sup loss for any deterministic estimator. Since $h^2$ is comparable to $\min(1,\delta^{2/3})$ for fixed scales, this proves the lower bound in \eqref{risk}, including saturation for large $\delta$. At $\delta=0$ the lower bound is zero. This completes Theorem~\ref{main}.

\section{Charged probes: an exact geometric--electric ambiguity and its repair}\label{charged}
We now ask whether the previous reconstruction of $\Omega$ really distinguishes metric drift from a temporal electromagnetic coefficient. Keep \eqref{metric}, the same scalar nuisance and collar conventions. Let $A=\varphi(x)dt$ be an external real electromagnetic one-form, with $A_x=A_\phi=A_z=0$. Here $\varphi$ denotes an electrostatic potential, not the real neutral wave field. It belongs to $C^2[0,L]$, vanishes on the same collars, and has its own fixed jet caps, independent of the metric shift. The lower-bound prior contains a fixed $C^2$ product neighborhood of $(0,0)$ among collar-supported pairs at $V=0$. We use one neutral $m=0$ reference with mass parameter $\mu$ and shared $V$ and a complex charged scalar with known signed charge $q_e$, $0<|q_e|\le q_{\max}$, the same $\mu,V$, and calibrated boundary phase. This is a minimally coupled probe of an externally specified field, not a coupled Maxwell--Einstein solution. The boundary phase, proper time and angular orientation are fixed. For the two-sector experiment fix a positive integer $k$ (in particular $k=1$); constants may depend on $k,q_{\max}$ but not on the actual charge.

\subsection{Physical equation and observation}
With $\mathcal D_\alpha=\partial_\alpha-iq_e A_\alpha$, the wave equation is
\[
 |g|^{-1/2}\mathcal D_\alpha(|g|^{1/2}g^{\alpha\beta}\mathcal D_\beta\Psi)-(\mu+V)\Psi=0 .
\]
The inverse metric computed in Section 2 and its constant volume density give, on $z$-independent fields,
\[
 \Box_{g,A}=-(\partial_t+\Omega\partial_\phi-iq_e\varphi)^2+
 \partial_x^2+R^{-2}\partial_\phi^2 .
\]
Although $[\mathcal D_x,\mathcal D_t]=-iq_e\varphi'$, the $x$ row of the inverse metric is constant and has no mixed component; the displayed temporal square differentiates only in $t,\phi$. Thus for the complex sector $\Psi=e^{im\phi}w_m$,
\begin{equation}\label{chargedmode}
 w_{m,tt}-w_{m,xx}+2i B_m w_{m,t}+
 (\mu+V+m^2/R^2-B_m^2)w_m=0,\qquad B_m=m\Omega-q_e\varphi .
\end{equation}
The complete real quadratic term includes $-m^2\Omega^2+2mq_e\Omega\varphi-q_e^2\varphi^2$. No weak-field approximation is used. The neutral $m=0$ reference does not couple to $A$, so its temporal coefficient is zero, unlike a charged $m=0$ sector.

A single signed experiment measures the calibrated complex normal derivative of the drive $e^{im\phi}f(t)$, together with the neutral reference. For the repaired experiment a \emph{single} prescribed complex charged cosine drive has solution
\[
 \Psi=\tfrac12(e^{ik\phi}w_++e^{-ik\phi}w_-),\qquad
 w_\pm(0,t)=f(t),\quad B_\pm=\pm k\Omega-q_e\varphi .
\]
This is linear superposition within one charged field, not the real-part projection of a complex solution. Conjugation reverses both charge and harmonic, and is generally not a same-charge observation of the opposite sector. The metric unit normal is $\partial_x$ and $\mathcal D_x=\partial_x$; the fixed axial area and outward orientation give known factors. The complex normalized angular integrals
\[
 J_\pm(t)=\frac1\pi\int_0^{2\pi}e^{\mp ik\phi}\mathcal D_x\Psi(0,t,\phi)\dd\phi
 =w_{\pm,x}(0,t)
\]
are exact. Equivalently the normalized cosine and sine projections give $(J_++J_-)/2$ and $i(J_+-J_-)/2$, respectively, an invertible linear readout with charge-independent constants. Use residuals $F_\pm=J_\pm+f'$ and the same neutral residual $F_0$. The calibrated data consist of five real continuous traces, one neutral and both quadratures of each charged signed record. The known front is removed without differentiating noisy data. Magnitude-only or real-part-only detectors are not covered.

\subsection{Exact one-sector alias}
\begin{theorem}[Restricted charged data are genuinely ambiguous]\label{aliascharged}
For any fixed nonzero $m,q_e$, one signed charged angular sector, even with arbitrary causal inputs and a neutral axisymmetric reference, fails to distinguish the metric shift from the electrostatic potential. Under product slack there are physically inequivalent admissible pairs, with the same $V$ and with identical records for all times.
\end{theorem}
\begin{proof}
The replacement $(\Omega,\varphi)\mapsto(\Omega+a,\varphi+ma/q_e)$ leaves $B_m$ and hence the entire operator \eqref{chargedmode} unchanged, including its square; the neutral operator is unchanged. Choose a nonconstant real smooth bump $b$ compactly supported in the free interior, and compare $(0,0,0)$ against $(\epsilon q_e b/m,\epsilon b,0)$ for sufficiently small fixed $\epsilon>0$. The caps and physical requirement $|R\Omega|<1$ hold throughout the bounded charge range. Use identical transparent continuation of $V$ and zero continuation of both shifts; reduced operators coincide everywhere, so uniqueness yields equality for all time and all inputs in the two sectors. Nevertheless the field strength of the second world is $\dd A=\epsilon b'(x)\dd x\wedge\dd t$, nonzero somewhere, whereas the first is zero. Neither a gauge transformation (which preserves $\dd A$) nor a diffeomorphism can map a zero tensor to this nonzero one. A rigid angular rotation changes $\Omega$ only by a constant, so cannot eliminate the bump. This is a physical ambiguity of a restricted measurement, not gauge redundancy. The legal shift separation in this construction depends on charge; no charge-uniform positive shift ambiguity for the single-sector experiment is claimed.
\end{proof}

\subsection{Two signed channels and charge-uniform comparison}
For two admissible worlds at the same known $q_e$, write
\[
 P_\Omega(y)=\int_0^y(\Omega_1-\Omega_2)\dd x,\qquad
 P_\varphi(y)=\int_0^y(\varphi_1-\varphi_2)\dd x,
\]
with $H$ as in \eqref{prim}. Use $D_s(y)=(F_{s,1}-F_{s,2})(2y)$, $s=0,+,-$. Define the contrast of $B_s$ by its signed first primitive $P_s$. Then
\[
 P_+=kP_\Omega-q_e P_\varphi,\qquad
 P_-=-kP_\Omega-q_e P_\varphi .
\]
\begin{theorem}[Same-charge opposite-sector repair]\label{repaircharged}
With the two signed complex records and neutral reference there exist fixed $c,C>0$, uniform over $0<|q_e|\le q_{\max}$, such that
\begin{equation}\label{chargedcompare}
 c(\norm{P_\Omega}+|q_e|\norm{P_\varphi}+\norm H)
 \le \max_{s=0,+,-}\norm{D_s}
 \le C(\norm{P_\Omega}+|q_e|\norm{P_\varphi}+\norm H).
\end{equation}
The data determine $\Omega,\varphi,V$ exactly. Under the stated product slack the separate deterministic sup-loss minimax errors from the five real waveforms with error at most $\delta$ per coordinate satisfy
\[
 \mathcal R_\Omega(\delta;q_e)\asymp\min(1,\delta^{2/3}),
 \qquad
 \mathcal R_\varphi(\delta;q_e)\asymp\min(1,(\delta/|q_e|)^{2/3}).
\]
Both inequalities are uniform jointly in charge and noise, including saturation. At $q_e=0$, $\varphi$ is entirely invisible, with positive prior-scale minimax risk even at zero noise; the shift law and exact recovery of $V$ survive.
\end{theorem}
\begin{proof}
The proof in Sections 3--5 applies to the generic reduced equation $w_{tt}-w_{xx}+2a w_t+(Q+a^2)w=0$, with imaginary $a=iB_s$, $Q=\mu+V+k^2/R^2$ and $c=Q+a'$. This substitution is at the level of the actual reduced equation, not an assumption that $B_s$ is a physically admissible metric shift. In particular the Volterra estimates use only the sup caps of $a,a',a''$ and $Q$, and phases of absolute value one. The bound $|R\Omega|<1$ from the metric prior was not needed for the reduced kernel estimates. Here
\[
 \|B_s^{(j)}\|_\infty\le kK_{\Omega,j}+q_{\max} K_{\varphi,j}\quad (0\le j\le2),
 \qquad \norm Q\le\mu+K_V+k^2/R^2 .
\]
Hence every constant is independent of the actual value of $q_e$. No derivative or common modulus of $V$ is added. The finite-energy solution exists by the same phase-normalized kernel and auxiliary positive mass-weight energy estimate; the imaginary first-order term contributes zero to the real energy identity, with the bounded real zeroth order controlled by Gronwall regardless of sign.

The causal bilinear identity \eqref{W} uses the exact contrast $b_1-b_2=(V_1-V_2)-(B_{s,1}+B_{s,2})(B_{s,1}-B_{s,2})$. Thus in \eqref{S} replace $\Omega_1+\Omega_2$ by $B_{s,1}+B_{s,2}$. The single and double scattering weights in \eqref{N} retain the same derivative-free angular integration-by-parts estimate, including the lower-axis boundary and the diagonal limit in \eqref{bounds}; only the uniform coefficient caps change. The signed identity \eqref{signed} consequently holds with $P_s$ and $C_0=\exp(-i\int_0^y (B_{s,1}+B_{s,2})\dd x)$ and with uniform kernel bounds. From the scalar reference \eqref{D0}, and the inverse estimate following \eqref{signed}, each $\max(\norm{D_0},\norm{D_s})$ is uniformly equivalent to $\norm{P_s}+\norm H$. There is no subtraction of raw nonlinear traces from different kernels; this comparison is between two exact worlds separately in each channel. The exact linear inverse
\[
 P_\Omega=(P_+-P_-)/(2k),\qquad q_eP_\varphi=-(P_++P_-)/2
\]
and the triangle inequality give \eqref{chargedcompare}. Vanishing record contrast implies vanishing anchored primitives and hence equality of all three coefficients for nonzero charge.

For compatible worlds, neutral contrast is at most $2\delta$ and each charged complex contrast at most $2\sqrt2\delta$. Thus $\norm{P_\Omega}\le C\delta$ and $\norm{P_\varphi}\le C\delta/|q_e|$. Apply \eqref{interp} using the fixed second-derivative caps of the \emph{physical} contrasts, not those of $B_\pm$; combine primitives first. For the metric choose $h$ proportional to $\delta^{1/3}$, and for the electrostatic contrast to $(\delta/|q_e|)^{1/3}$ until the collar width or the prior sup cap controls the estimate. At zero noise use exact identification. Selecting a compatible world gives both upper bounds simultaneously. If one instead recovered $B_\pm$ pointwise and divided the errors by $|q_e|$, that would not give the sharp small-charge law.

For matching lower bounds use the compact bump $b_h=\gamma h^2\psi'((x-x_*)/h)$ of Section 6 with anchored primitive $P_h=\gamma h^3\psi((y-x_*)/h)$, fixed small $\gamma>0$, $0<h\le h_0$. The two jet caps and product slack permit both pure-field perturbations. With $V=0$, vary only $\Omega$ against the zero baseline; then $P_\pm=\pm kP_h$, $H=0$ and \eqref{chargedcompare} bounds the \emph{full} waveform distance by $C h^3$. Vary only $\varphi$ instead; then $P_+=P_-=-q_eP_h$, and the full distance is bounded by $C|q_e|h^3$. Both have neutral distance zero and physical sup separation proportional to $h^2$ in the varied field. Taking $h=\min(h_0,c\delta^{1/3})$ in the former and $h=\min(h_0,c(\delta/|q_e|)^{1/3})$ in the latter, the common midpoint is compatible with both worlds, giving half the separation as a lower bound on worst-case error. This proves both stated sharp saturated laws. At $q_e=0$, the signed effective coefficients become $\pm k\Omega$, independently of $\varphi$; fixed distinct pure electrostatic bumps give identical data even at zero noise. The shift result and neutral scalar estimate remain valid. The nonzero-charge formula is not interpreted by evaluating $0/0$.
\end{proof}

This extension complements general gauge-aware inverse hyperbolic and optical Aharonov--Bohm results \cite{eskinGauge,eskinAB}. Those compare DN operators and address gauge and coordinate equivalences; here the nonzero-field versus zero-field alias is caused by restricting the physically accessible angular sector. The opposite-sector repair uses the same field charge, a rough \emph{shared} scalar nuisance, and fixed calibrated frame. The charge-uniform result concerns the potential in this gauge, not its spatial derivative or arbitrary gauge-invariant field observables. In the simultaneous small-noise/small-charge limit, consistency of the electrostatic potential requires $\delta/|q_e|\to0$; the metric does not pay that singular cost. No minimal channel count, arbitrary unknown magnetic potential, independently varying scalar nuisances, finite temporal tags, laboratory hardware or self-consistent dynamical geometry is asserted.

\section{Removing the neutral reference in the presence of an azimuthal potential}\label{magnetic}
The preceding theorem used a neutral reference to control the scalar primitive before estimating the temporal coefficient. This reference is useful but is not necessary with coherent complex readout. The two signed primitives have different complex directions on the diagonal of the same exact bilinear identity. We exploit that structure, then allow an additional independent physical azimuthal vector potential. In this larger model even the optimal pointwise stability of the physical electrostatic potential changes.

\subsection{A single complex response for two real reduced coefficients}
Consider the generic reduced equation
\[
 u_{tt}-u_{xx}+2iB(x)u_t+(Q(x)-B(x)^2)u=0
\]
with the actual ramp, transparent continuation, and residual conventions of Section 2. Here $B$ is real, collar-zero, $C^2$ with the same type of fixed jet caps and $Q$ is real continuous with a fixed sup cap; the cap on $Q$ need not depend on a derivative or a uniform continuity modulus. Define the two-world primitives
\[
 P_B(y)=\int_0^y(B_1-B_2)(x)\dd x,\qquad
 H_Q(y)=\int_0^y(y-x)(Q_1-Q_2)(x)\dd x.
\]
Write $D(y)$ for the contrast of the complex residuals at $2y$.
\begin{lemma}[Complex diagonal separation]\label{complexsplit}
There exist $c,C>0$ depending only on the coefficient caps and the interval such that
\[
 c(\norm{P_B}+\norm{H_Q})\le\norm D\le
 C(\norm{P_B}+\norm{H_Q}).
\]
In particular one complex ramp determines both real reduced coefficients.
\end{lemma}
\begin{proof}
The derivation in Sections 3--5 and the generic substitution in Section~\ref{charged} apply here with $a=iB$, $c=Q+a'$. In the bilinear identity the zeroth-order contrast is exactly
$(Q_1-Q_2)-(B_1+B_2)(B_1-B_2)$, so the latter term enters $S$ as in \eqref{S}. The characteristic normalization, the two averaged scattering tails and the lower-axis term in their derivative cancellation require only the sup caps of $a,a',a'',Q$; thus the bounds in \eqref{bounds} are unchanged in type. No spatial derivative of $Q$ is introduced. Anchor the new primitives at zero, obtaining \eqref{signed} with $P_B,H_Q$ and unit phase $C_0=\exp(-i\int_0^y(B_1+B_2)\dd x)$:
\[
 D=-2iC_0P_B-2C_0H_Q+
 \int_0^y P_B(x)S_x(y,x)\dd x-
 \int_0^y H_Q(x)N_{xx}(y,x)\dd x.
\]
The upper comparison follows by the triangle inequality. Multiply by $\overline{C_0(y)}$. Since both primitives are real, the sum of the two diagonal terms has absolute value $2\sqrt{P_B(y)^2+H_Q(y)^2}$. Thus
\[
 2\sqrt{P_B(y)^2+H_Q(y)^2}\le
 \norm D+C\int_0^y (|P_B(x)|+|H_Q(x)|)\dd x.
\]
The sum in the integrand is bounded by $\sqrt2$ times the Euclidean norm. Gronwall gives the claimed inverse. Equality of full records means both anchored primitives vanish, hence both continuous coefficients agree on the closed shell.
\end{proof}
The lemma also strengthens the original neutral-field theorem: the two real quadratures of the actual cosine experiment already determine $\Omega,V$, with the same shift risk as Theorem~\ref{main}. No additional axisymmetric drive is required for this conclusion. It likewise removes the neutral reference from the repaired electrostatic experiment in Theorem~\ref{repaircharged}. The original theorems and their lower pairs are retained.

\subsection{Physical reduction with electric and azimuthal potentials}
Keep the metric \eqref{metric} and the previous collar, scalar nuisance and coherence conventions. Now take a real external one-form
\[
 A=\varphi(x)\,dt+\chi(x)\,d\phi .
\]
The physical electrostatic potential $\varphi$ and the azimuthal potential $\chi$ are both $C^2$ with independent sup and jet caps and both vanish on the same fixed collars as $\Omega$. There is no $A_x$ or $A_z$. For lower bounds assume a fixed product $C^2$ neighborhood of zero in the three collar-supported coefficients with $V=0$, independent of the charge. The prior on $V$ is unchanged. We use $0<|q_e|\le q_{\max}$, with fixed nonzero integer $k>0$, and define
\[
 W=\varphi+\Omega\chi .
\]
This effective temporal potential is real, collar-zero and has a uniform $C^2$ cap by the product rule. Since $\mathcal D_t=\partial_t-iq_e\varphi$ and $\mathcal D_\phi=\partial_\phi-iq_e\chi$ commute (the potentials depend only on $x$), the inverse metric and constant $x$ row yield
\[
 \Box_{g,A}=-(\mathcal D_t+\Omega\mathcal D_\phi)^2+
 \partial_x^2+R^{-2}\mathcal D_\phi^2+\partial_z^2.
\]
The terms $[\partial_x,\mathcal D_t]$ and $[\partial_x,\mathcal D_\phi]$ are not being set to zero; they do not occur in the mixed rows of this actual divergence-form operator. For $m=\pm k$ the equation is exactly the generic reduced equation of Lemma~\ref{complexsplit} with
\begin{align}
 B_m&=m\Omega-q_e W,\
 Q_m&=\mu+V+R^{-2}(m-q_e\chi)^2.\label{magQ}
\end{align}
In particular $Q_m$ is real, continuous and uniformly sup-bounded, even though its common $V$ may be arbitrarily rough subject to continuity. All bounds on $B_m,B_m',B_m''$ are uniform in the actual charge. No Born truncation is performed.

The \emph{only} drive now is the same complex charged cosine of Section~\ref{charged}, with solution $(e^{ik\phi}w_++e^{-ik\phi}w_-)/2$. Measure the two independently calibrated signed complex projections
\[\pi^{-1}\int_0^{2\pi} e^{\mp ik\phi}\mathcal D_x\Psi\dd\phi=w_{\pm,x}(0,t).\] The positive-$x$ unit normal and $A_x=0$ ensure that the normal derivative is unchanged. Subtract the known direct front exactly as before. These are four real traces from one drive; conjugation of the field reverses charge and cannot manufacture the other signed same-charge record.

\subsection{Joint charge-uniform identification and precision}
For a two-world contrast $G$, write $P_G$ for its first anchored primitive and $H_G$ for its second anchored primitive. Use $P_\pm=P_{B_{\pm k}}$ and $H_\pm=H_{Q_{\pm k}}$. By Lemma~\ref{complexsplit},
\[
 \max_{s=+,-}\norm{D_s}\asymp
 \norm{P_+}+\norm{P_-}+\norm{H_+}+\norm{H_-}
\]
with constants uniform for the charge range. The exact sums and differences are
\begin{align*}
 P_+-P_-&=2k P_\Omega,&P_++P_-&=-2q_eP_W,\\
 H_+-H_-&=-4kq_eR^{-2}H_\chi,&
 (H_++H_-)/2&=H_{V+q_e^2\chi^2/R^2}.
\end{align*}
These are combinations of recovered two-world primitives, not a subtraction of raw nonlinear waveforms with different Volterra kernels.

\begin{theorem}[One charged cosine with signed complex readouts]\label{magneticmain}
For every nonzero charge in the specified bounded range, the four calibrated real traces of the single charged cosine identify the true $\Omega,\varphi,\chi,V$ exactly. In the deterministic uniform error model with at most $\delta$ in each real residual trace, the separate sup-loss minimax risks under product slack are jointly sharp in charge and noise:
\begin{align*}
 \mathcal R_\Omega&\asymp\min(1,\delta^{2/3}),&
 \mathcal R_W&\asymp\min(1,(\delta/|q_e|)^{2/3}),\\
 \mathcal R_\chi&\asymp\min(1,(\delta/|q_e|)^{1/2}),&
 \mathcal R_\varphi&\asymp\min(1,(\delta/|q_e|)^{1/2}).
\end{align*}
At zero noise the nonzero-charge risks vanish. At zero charge the electromagnetic potentials are invisible; the metric and scalar nuisance remain identifiable.
\end{theorem}
\begin{proof}
Exact equality of records gives equality of all four reduced primitives. For nonzero charge the preceding linear identities, exact differentiation and $\varphi=W-\Omega\chi$ give equality of every physical coefficient. For two compatible noisy worlds, each complex waveform contrast is at most $2\sqrt2\delta$. Hence
\[
 \norm{P_\Omega}\le C\delta,\qquad
 \norm{P_W}\le C\delta/|q_e|,\qquad
 \norm{H_\chi}\le C\delta/|q_e|.
\]
For the first two, the bounded physical second derivatives and collars permit use of \eqref{interp}. For the second primitive $H$ of a real contrast $g\in C^2$ use
\[
 \frac{H(x+h)-2H(x)+H(x-h)}{h^2}
 =\frac1{h^2}\int_{-h}^h(h-|v|)g(x+v)\dd v .
\]
The even kernel has unit integral and second moment $h^2/6$. Its approximation error is at most $h^2\norm{g''}/12$, while the increment is bounded by $4\norm H/h^2$. Outside the collars choose $h$ proportional to $\norm H^{1/4}$ for small errors, below the two collar widths; inside, $g=0$. The fixed sup caps handle larger errors. Thus the first derivative and second primitive comparisons give respectively $2/3$ and $1/2$ exponents. The physical potential contrast obeys
\[
 \norm{\varphi_1-\varphi_2}\le
 \norm{W_1-W_2}+C(\norm{\Omega_1-\Omega_2}+\norm{\chi_1-\chi_2}).
\]
Since $\delta\le q_{\max}(\delta/|q_e|)$, this proves its stated upper modulus. Choose one compatible world for all four estimates; no differentiation of a noisy trace is required.

For the lower bounds use a nonzero $\psi\in C_c^\infty(-1,1)$ with derivatives nonzero, fixed small $\gamma>0$, and the compact perturbations
\[
 u_h=\gamma h^2\psi'((x-x_*)/h),\qquad
 v_h=\gamma h^2\psi''((x-x_*)/h)
\]
for $0<h\le h_0$ sufficiently small. Their first and second anchored primitives, respectively, are exactly $\gamma h^3\psi((y-x_*)/h)$ and $\gamma h^4\psi((y-x_*)/h)$, zero outside the support; both families have fixed bounded second jets. In every pair fix $V=0$.
\begin{enumerate}
\item Vary only the metric between $\pm u_h$ and keep $\varphi=\chi=0$. The two $B_m$ contrasts scale as $u_h$; $Q_m$ is unchanged, so the full waveform difference is $O(h^3)$ by Lemma~\ref{complexsplit}. The shift separation has order $h^2$.
\item Vary only $\varphi$ between $\pm u_h$ with $\Omega=\chi=0$. Then $W=\varphi$, $Q_m$ unchanged and the waveform difference is $O(|q_e|h^3)$; the $W$ separation has order $h^2$.
\item Vary only $\chi$ between $\pm v_h$, with $\Omega=\varphi=0$. Then $W=0$ and $B_m$ unchanged, while $Q_m$ differs exactly by $-4mq_e v_h/R^2$, because the quadratic $q_e^2v_h^2$ terms are identical. The waveform difference is $O(|q_e|h^4)$ and the azimuthal separation has order $h^2$.
\item To vary the true electric potential at the slower rate take the same fixed nonzero small compact smooth $\Omega_0$ in both worlds, with a nonzero constant plateau containing all the bump supports. Set $\chi_1=v_h,\chi_2=-v_h$ and $\varphi_j=-\Omega_0\chi_j$. Then $W=0$ in both worlds and $B_m$ identical, while the full $Q_m$ contrast is exactly as in the previous pair. The waveform difference remains $O(|q_e|h^4)$, yet the true electric potential separation is $2|\Omega_0(x_*)|\gamma h^2\norm{\psi''}>0$.
\end{enumerate}
The independent product slack ensures all four constructions are legal, including the fixed plateau and the product in the last pair. The squared magnetic term cancels without adjusting $V$ and the quadratic temporal term is included in the full reduced comparison. For the first two constructions choose $h=\min(h_0,c\delta^{1/3})$ and $h=\min(h_0,c(\delta/|q_e|)^{1/3})$ respectively; for both remaining constructions choose $h=\min(h_0,c(\delta/|q_e|)^{1/4})$. A fixed sufficiently small $c>0$ makes the common coordinatewise midpoint an admissible noisy observation for either world. Half the coefficient separation lower bounds the risk for every estimator. This yields each claimed saturated modulus jointly in charge and noise, including arbitrarily small nonzero charge. The zero-noise result follows from injectivity. At $q_e=0$ both electromagnetic potentials disappear from the equation and fixed different pure perturbations produce exact aliases; the zero-charge metric/ordinary scalar problem is covered by Lemma~\ref{complexsplit}.
\end{proof}
The distinction between $W$ and the actual $\varphi$ matters: an electric/azimuthal variation can maintain the effective temporal coefficient exactly while the magnetic square changes only through the weaker second-primitive observation. The slower electric-potential exponent is therefore not an artifact of subtracting approximate reconstructions. The fields in the lower pairs are compactly supported in the fixed gauge; a nonconstant $\chi$ produces nonzero $\dd A$ through $\chi'\,dx\wedge d\phi$. We do not infer sharp estimates on derivatives of the potentials, general magnetic fields, or unrestricted gauge-invariant quantities from these pointwise estimates alone; Section~\ref{observerfield} proves a separate sharp continuous-record result for specified observer-field components.

\section{Exact finite tags: sharp recovery of the temporal coefficients}\label{finitetags}
We now keep the entire physical model and the single charged cosine experiment of Section~\ref{magnetic}, but replace continuous readout by exact samples. Throughout Sections~\ref{finitetags}--\ref{roughobstruction}, $q_e\ne0$ is fixed and known, as are $k>0$, the geometry, collars and physical jet caps. We retain the original arbitrary real continuous, sup-bounded common scalar $V$ with $\mu+V>0$; in particular it need not vanish in either collar. We use the notation $\varphi,\chi$ for the actual electric and azimuthal potentials (respectively $\Phi,\Psi$ in alternative potential notation), and $W=\varphi+\Omega\chi$. The wave field is not denoted by either potential in these sections.

A deterministic menu consists of at most $n$ predetermined times in $[0,2L]$, common to both signed complex residuals. A tag gives four real numbers, not four independently selectable times. For a target $G$, put
\begin{equation}\label{tagrisk}
 \mathcal T_G(n)=\inf_{\mathbf t,\widehat G}\ \sup_{\text{admissible worlds}}
 \norm{\widehat G(\mathcal Y_{\mathbf t})-G},
\end{equation}
where $\mathcal Y_{\mathbf t}$ is the exact vector of signed samples and the infimum is over such menus and deterministic estimators. The norm is spatial sup loss, not error at a preassigned spatial point. All finite-tag constants may depend on the fixed nonzero charge. We do not infer a noisy-sample or adaptive/randomized-menu theorem from this model.

\begin{theorem}[Partial sharp finite-tag theorem]\label{tagtheorem}
Under the physical product slack of Theorem~\ref{magneticmain}, for all sufficiently large $n$,
\begin{align}
 \mathcal T_\Omega(n)&\asymp n^{-2},&\mathcal T_W(n)&\asymp n^{-2},\label{tagsharp}\\
 c n^{-2}\le\mathcal T_\chi(n)&\le C n^{-4/3},&
 c n^{-2}\le\mathcal T_\varphi(n)&\le C n^{-4/3}.\label{tagbracket}
\end{align}
All upper bounds hold simultaneously for the common uniform menu $t_i=2iL/n$, $1\le i\le n$, without slack. Each lower bound holds for every predetermined common menu, via exact equal-record pairs; the pairs may differ between targets. The exponents for $\chi$ and $\varphi$ are not determined by the bracket.
\end{theorem}

\subsection{Exact comparison and the preliminary sample bound}
For one signed sector suppress $m$ temporarily. For a pair of worlds use $a_j=iB_j$, $c_j=Q_j+a_j'$, $A_j(x)=\exp(-\int_0^x a_j)$, $C_0=A_1A_2$, and write $P=P_B$, $H=H_Q$ as in Lemma~\ref{complexsplit}. All contrasts below are world 1 minus world 2. In the notation of Sections 3--5, with $S=2iM_0-(B_1+B_2)N$, the exact identity is
\begin{equation}\label{tagidentity}
 \overline{C_0(y)}D(y)=-2iP(y)-2H(y)+\mathcal R(y),\qquad
 \mathcal R(y)=\overline{C_0(y)}\left(\int_0^y P S_x\dd x-\int_0^y H N_{xx}\dd x\right).
\end{equation}
The diagonal is orthogonal because $P,H$ are real and $|C_0|=1$. This non-Hermitian bilinear comparison retains the full $Q-B^2$ contrast. By Lemma~\ref{complexsplit}, $\norm P+\norm H\asymp\norm D$, with constants independent of a modulus of continuity of $Q$.

In the characteristic notation $u=(t+x)/2$, $v=(t-x)/2$, $K(u,v)=A(u-v)T(u,v)$ and $J=T_u$. The relation $T(u,u)=0$, $T_v(u,u)=-J(u,u)$ implies that the physical tail derivative at the boundary is $B_{\rm tail,x}(0,t)=J(t/2,t/2)$. From \eqref{F} and the actual ramp $f=t_+$ on the horizon,
\[
 F(t)=\int_0^t J(\tau/2,\tau/2)(t-\tau)\dd\tau,
 \qquad \frac{d^2}{dy^2}F(2y)=4J(y,y).
\]
The latter is continuous and uniformly bounded, by the first-partial control in Section 3, with one-sided endpoint derivatives. This assertion does not differentiate $V$.

Let $h=L/n$, $y_i=ih$. If two worlds give the same signed samples, then $D_m(y_i)=0$ for $1\le i\le n$; the front-subtracted value $D_m(0)=0$ is known without an additional tag. The cell Dirichlet Green function for the second derivative has absolute integral $(y-y_i)(y_{i+1}-y)/2$; hence even for complex $D_m$,
\begin{equation}\label{tagprelim}
 \norm{D_m}\le Ch^2,\qquad \norm{P_m}+\norm{H_m}\le Ch^2.
\end{equation}
Direct continuous-record interpolation would give only $O(h^{4/3})$ for $\Omega,W$ and $O(h)$ for $\chi,\varphi$. The additional information is the exact orthogonal diagonal at the nodes, together with new regularity of the averaged comparison kernels.

\subsection{One observation derivative without a scalar derivative cap}
\begin{lemma}[Uniform observation-variable Lipschitz bound]\label{taglip}
On the closed triangle $0\le x\le y\le L$, the exact kernels $N_{xx}$ and $S_x$ are bounded and Lipschitz in $y$ at fixed $x$, uniformly over the reduced worlds with bounded $C^2$ jets of $B$ and continuous bounded $Q$. No derivative or common continuity modulus of $Q$ is required.
\end{lemma}
\begin{proof}
First take smooth auxiliary coefficients with the same bounds (or uniformly bounded enlargements of the caps in the approximation). By \eqref{Kpure} the only uncontrolled pure terms of the characteristic second derivatives are
\[
 K_{uu}=-\tfrac12 A(u-v)M(u,v)c'(u)+\widetilde R_u,
 \qquad K_{vv}=\tfrac12 A(u-v)M(v,v)c'(v)+\widetilde R_v,
\]
where $M(u,v)=\exp(-2\int_{u-v}^u a)$; the remainders, first partials and mixed partial are bounded. These are the exact formulas of Section 3, including the lower-axis bracket in \eqref{Ru} and the diagonal chain rule in \eqref{Rv}.

Use $d=y-x$, $s=2d$, $K_j^\theta=K_j(x+d\theta,d\theta)$ and $U,Z,\Sigma$ as in \eqref{N}--\eqref{M0}. In particular the step average is
\[
 M_0=C_0+s\int_0^1 U\dd\theta+s^2\int_\Sigma Z\dd\theta\dd\eta,
 \qquad N_y=2M_0.
\]
The last identity follows by differentiation of the physical ramp convolution in excess time, with $ds/dy=2$; it includes the front term. At fixed angle the chain-rule operators are $(1-\theta)\partial_u-\theta\partial_v$ for $x$ and $\theta(\partial_u+\partial_v)$ for $y$. The multipliers of the two potentially singular pure terms in the second derivatives of $M_0$ are
\[
 \begin{array}{c|cc}
 &K_{uu}&K_{vv}\\\hline
 xx&(1-\theta)^2&\theta^2\\
 xy&\theta(1-\theta)&-\theta^2
 \end{array}
\]
All mixed terms, prefactor and exterior-phase derivatives, and products of first derivatives are bounded. For the double tail with a second derivative on the first factor, hold $\eta$ fixed and integrate in $\theta$ over $[0,1-\eta]$; for a derivative on the other tail exchange the roles. The partner tail is independent of the integrated angle. In either single or double tail, an uncontrolled contribution has the form
\[
 \int_0^b w(\theta)c'(\xi+d\theta)\dd\theta,
 \quad \xi\in\{x,0\},\quad b\in[0,1],\quad
 |w|+|w_\theta|\le C.
\]
The weight includes polynomial factors, bounded phases and any partner. Its derivative uses only first phase derivatives, including the total derivative of $M(v,v)$. For $d>0$ exactly
\begin{equation}\label{tagangle}
 d\int_0^b w c'(\xi+d\theta)\dd\theta
 =[w c(\xi+d\theta)]_0^b-\int_0^b w_\theta c(\xi+d\theta)\dd\theta.
\end{equation}
Both endpoint terms are retained: unlike the ramp weights in \eqref{N}, the step weights need not vanish at the top. The bound is $O(1)$ on the right even for a degenerate slice (where the identity is zero). The single-tail factor $s$ and double-tail factor $s^2$ compensate $1/d$, giving $O(1)$ and $O(d)$, respectively. Integration over the remaining angle has bounded measure. This proves $|(M_0)_{xx}|+|(M_0)_{xy}|\le C$ for $d>0$; it does not bound the raw pure tail derivatives.

For smooth coefficients, therefore,
\begin{align*}
 (N_{xx})_y&=2(M_0)_{xx},\\
 (S_x)_y&=2i(M_0)_{xy}-2(B_1+B_2)'M_0-2(B_1+B_2)(M_0)_x.
\end{align*}
The right sides are uniformly bounded on the open triangle. The predecessor's closed-triangle construction (Section 4) gives continuous diagonal limits for $N_{xx},S_x$ and uniform convergence of these kernels when $B$ converges in $C^2$ and $Q$ uniformly. Extend the smooth Lipschitz inequalities to the diagonal by continuity, then take such approximations separately for each continuous $Q$. The constants do not depend on the approximation's derivative size or rate. The limiting Lipschitz difference inequalities hold on the whole closed triangle; convergence of the additional $y$ derivatives is neither needed nor asserted.
\end{proof}

\subsection{Nodal reconstruction and uniform upper bounds}
For each sector, comparison of the two integrals in \eqref{tagidentity} at $y\le z$ uses the Lipschitz lemma on $[0,y]$, including the phase-normalization variation, and kernel boundedness on the added interval $[y,z]$. Thus
\begin{equation}\label{tagrem}
 \operatorname{Lip}(\mathcal R_m)\le C(\norm{P_m}+\norm{H_m})\le Ch^2,
 \qquad 2iP_m(y_i)+2H_m(y_i)=\mathcal R_m(y_i).
\end{equation}
The last equality is the exact same-data nodal condition, including the known node zero. The remainder is a two-world comparison object, not directly computable from the sample vector alone.

We use the following elementary derivative estimate. If $g\in C^3[0,L]$ and its uniform nodal increments satisfy $|g(y_{i+1})-g(y_i)|\le Ah$, then for $n\ge2$,
\begin{equation}\label{tag3point}
 \norm{g'}\le C(A+h^2\norm{g'''}).
\end{equation}
Indeed at any $x$ use a block of three consecutive nodes containing $x$, including the first and last blocks at the endpoints. Taylor expansion about $x$ to degree two has residuals $O(h^3\norm{g'''})$. The derivative of the quadratic interpolant is a linear functional of the three values, with weights of size $O(1/h)$, zero sum and exact differentiation of quadratics. Its error from $g'(x)$ is $O(h^2\norm{g'''})$, and subtracting one nodal value bounds the interpolant derivative by $CA$.

Take imaginary parts of \eqref{tagrem}. Since $P_m'''=\Delta B_m''$ is capped, \eqref{tag3point} with $A=Ch^2$ proves $\norm{\Delta B_m}\le Ch^2$. The exact signed coefficient identities of Section~\ref{magnetic} then give $\norm{\Delta\Omega}+\norm{\Delta W}\le C h^2$.

For the real parts, use the exact primitive difference $G=H_+-H_-$, satisfying
\[
 G''=-4kq_eR^{-2}\Delta\chi,\qquad G\in C^4,
 \qquad U_c=(H_++H_-)/2=H_{V+q_e^2\chi^2/R^2}.
\]
Here $H$ with a coefficient subscript means the anchored second primitive of its two-world contrast. Cancellation of the common scalar occurs at this coefficient level, not by treating the two nonlinear waveform kernels as identical. The nodal increments of $G$ are bounded by $Ch^3$ from the real parts of \eqref{tagrem}. The three-node estimate gives $\norm{G'}\le Ch^2$. For $g=\Delta\chi$ and its second primitive $H_\chi$, outside the fixed collars and at radius $r$ below both collar widths,
\[
 \left|g(x)-\frac{H_\chi'(x+r)-H_\chi'(x-r)}{2r}\right|
 \le \tfrac16 r^2\norm{g''},\qquad
 \left|\frac{H_\chi'(x+r)-H_\chi'(x-r)}{2r}\right|\le C h^2/r .
\]
The first inequality is the Taylor bound for the uniform interval average; inside the collars $g=0$. Taking $r=L(h/L)^{2/3}$ for small $h$ proves $\norm{\Delta\chi}\le Ch^{4/3}$. The fixed bounds and $\varphi=W-\Omega\chi$ give the identical upper order for $\varphi$.

For each feasible vector choose one compatible actual physical world and return its four coefficients; on infeasible vectors choose any output. Pairwise bounds on the feasible fiber give all the stated deterministic risks, without compactness of the rough-scalar prior or a numerical reconstruction algorithm. The proof uses exact samples and does not assume that waveform interpolation recovers derivatives with these sharper rates.

\subsection{Exact arbitrary-menu lower bounds}
Fix any menu of at most $n$ common tags. Choose a fixed closed interval $I$ of positive length strictly in the free interior. Put $M=4n+1$, $\ell=|I|/(3M)$ and choose $M$ disjoint width-$2\ell$ bump intervals in $I$ with centers $x_j$. Fix $b\in C_c^\infty(-1,1)$ real with $\norm b=1$. For $z\in\partial[-1,1]^M$ set
\[
 u_z(x)=\gamma\ell^2\sum_{j=1}^M z_j b((x-x_j)/\ell).
\]
Then $u_{-z}=-u_z$, $\norm{u_z}=\gamma\ell^2$, $\norm{u_z'}\le\gamma\ell\norm{b'}$, $\norm{u_z''}\le\gamma\norm{b''}$. Fix $\gamma>0$ small by product slack, independently of the menu and $n$. In the following four continuous families keep $V=0$:
\begin{enumerate}
\item $(\Omega,\varphi,\chi)=(u_z,0,0)$ for the shift;
\item $(0,u_z,0)$ for $W$;
\item $(0,0,u_z)$ for $\chi$;
\item $(\Omega_0,-\Omega_0u_z,u_z)$ for $\varphi$, where $\Omega_0$ is a fixed small smooth collar-zero shift, equal to a nonzero constant $\omega_0$ throughout $I$. This family has $W=0$ exactly; the product respects the independent physical caps.
\end{enumerate}
The forward map to the $4n$ real sample entries (pad with zeros if fewer tags are used) is continuous in $z$ by Lemma~\ref{complexsplit} and continuous variation of the reduced coefficients. The cube boundary is antipodally homeomorphic to $S^{4n}$, by radial normalization in the max norm. The Borsuk--Ulam theorem gives opposite $z,-z$ with identical sample vectors in each family separately. These are equal samples of the full nonlinear physical equations, not a rank count or a Born approximation. In the last family the magnetic square cancels and the temporal coefficient is the same, but no such simplification is required by the theorem. The respective target separations are $2\gamma\ell^2$ for the first three families and $2|\omega_0|\gamma\ell^2$ in the fourth; the nonconstant electromagnetic bumps change the field strength, not just the gauge. Triangle inequality for any estimator on the common data forces at least half that separation on one world. This proves $cn^{-2}$ for each target for every menu, including repeats, and completes Theorem~\ref{tagtheorem}. No common antipodal vector across the four families, specified spatial location of the contrast, or adaptive-menu result is implied.

\section{Why the rough common scalar prevents a simple second-order transfer}\label{roughobstruction}
The magnetic bracket in \eqref{tagbracket} is not resolved by taking another difference of the nodal relation. To make the issue precise, let $\Delta_h^2 f(y)=f(y+h)-2f(y)+f(y-h)$. A sufficient estimate on actual equal-sample fibers would be
\begin{equation}\label{tagdesired}
 |\Delta_h^2\operatorname{Re}(\mathcal R_+-\mathcal R_-)(y_i)|\le Ch^4
\end{equation}
at interior nodes. By \eqref{tagrem} this would bound $\Delta_h^2 G/h^2$ by $Ch^2$ there; the bounded fourth derivative of $G$ makes this an $O(h^2)$ approximation to $G''$, and interpolation of the $C^2$ coefficient $G''$ between the nodes (using the zero collars at the ends) would give the missing $O(h^2)$ error for $\chi,\varphi$. The once-observation Lipschitz bound alone gives only $O(h^3)$ adjacent increments. In particular $U_c$ has a bounded second derivative and $\norm{U_c}\le Ch^2$, so $\norm{U_c'}\le Ch$ by one-sided or centered first differences at radius $h$; it has no uniform third-derivative cap.

\subsection{The unaveraged terms and the signed phase}
For smooth auxiliary worlds use the same kernels as in Section~\ref{finitetags}. Differentiation in physical excess time before rescaling, including both single tails and the tail--tail integral, gives
\begin{align}
 N_{yy}=4\bigg[&A_1(x)K_2(y,d)+A_2(x)K_1(y,d)\notag\\
 &+s\int_0^1 K_1^\theta K_2^{1-\theta}\dd\theta\bigg],\qquad d=y-x,\quad s=2d.\label{tagendpoint}
\end{align}
The factor four comes from $t=2y$. At fixed $y$, two $x$ derivatives of $K_j(y,d)$ give $(K_j)_{vv}(y,d)$. The pure derivative formula \eqref{Kpure} therefore yields
\begin{equation}\label{tagsingularity}
 N_{xxyy}(y,x)=2C_0(x)\sum_{j=1}^2 M_j(d,d)c_j'(d)+O(1).
\end{equation}
For completeness, the regular terms from the single tails involve only bounded exterior-phase derivatives, first derivatives and the regular pure remainder. In the double-tail term each pure singular derivative occurs under the angle integral with a bounded polynomial/phase weight and the other tail as partner. Now the partner depends on the integrated angle, but its first angle derivative is bounded by the first partials of the partner and the affine argument derivatives. Use \eqref{tagangle}, reversing the angle for the second tail, retaining both endpoints; the factor $s$ cancels $1/d$. Derivatives of $s$, cross partials and products of first partials are bounded. Thus the $O(1)$ is uniform on the open triangle with only the original caps, all scattering terms retained. When normalizing by $\overline{C_0(y)}$, its first and second derivatives contribute only bounded terms by Lemma~\ref{taglip} and the bounded kernel itself.

For identical temporal backgrounds in the two worlds and $\chi=0$, the real phase multiplying each rough $V_j'(d)$ in the normalized kernel is
\[
 2\cos\left(2\int_x^y B_m(z)\dd z-2\int_0^d B_m(z)\dd z\right).
\]
If $x,y$ lie in a nonzero constant $\Omega,W$ plateau and $d$ is shorter than the inner collar, the second integral vanishes. The difference of the two signs' cosine factors is generally nonzero:
\begin{equation}\label{tagweight}
 w(d)=\cos(2d(k\Omega_0-q_eW_0))-\cos(2d(-k\Omega_0-q_eW_0))
 =2\sin(2dk\Omega_0)\sin(2dq_eW_0).
\end{equation}
The shared scalar alone does not cancel this singular term. A pointwise kernel obstruction, however, is not an integrated one: one might try the exact integration by parts
\[
 \int_0^y H(x)w_0(y,x)c'(y-x)\dd x
 =-[Hw_0c(y-x)]_0^y+\int_0^y(H'w_0+H\partial_x w_0)c(y-x)\dd x
\]
for a smooth weight $w_0$. The common $H'$ component can be $O(h)$ rather than $O(h^2)$, and zero cell integrals of $H'$ cancel only cell-constant factors. We next show that the integrated real remainder actually violates the proposed estimate under the simpler primitive constraints, even with exact double nodal zeros.

\subsection{A physical obstruction after full Volterra integration}
\begin{theorem}[Integrated remainder obstruction, not a data alias]\label{tagobstructionthm}
Assume positive scalar sup cap and nondegenerate physical product slack. For the uniform grid and $h\to0$, there are pairs of admissible smooth worlds (with no uniform scalar derivative cap) with identical $\Omega,\varphi,\chi$ in both worlds, $P_+=P_-=0$, $H_+=H_-=U_h$, and
\[
 \norm{U_h}\le Ch^2,\quad \norm{U_h'}\le Ch,\quad
 \norm{U_h''}\le C,\quad U_h(y_i)=U_h'(y_i)=0\ \text{for every }i.
\]
For a sequence of interior nodes $y_n$ and $r=L(h/L)^{2/3}$, the full normalized signed real remainder $T_h=\operatorname{Re}(\mathcal R_+-\mathcal R_-)$ obeys
\[
 |\Delta_h^2 T_h(y_n)|\asymp h^4/r\asymp h^{10/3}.
\]
Thus \eqref{tagdesired} does not follow from the displayed primitive conditions, even with the first derivative zero at all nodes. These diagnostic worlds do not have equal sampled records and do not furnish a magnetic or electric inverse lower bound.
\end{theorem}
\begin{proof}
Choose a closed free-interior interval $I$ strictly to the left of an interior point $y_*$ in a small common neighborhood, such that for $x\in I$ and all $y$ near $y_*$,
\[
 0<d_{\min}\le y-x\le d_{\max}<l_-.
\]
Such a neighborhood fits in the nonempty free interior. Take identical smooth collar-zero $\Omega,\varphi$ in the two worlds with constant values $\Omega_0,W_0=\varphi_0$ throughout this neighborhood, and $\chi=0$. Choose the small constants with $k\Omega_0,q_eW_0>0$ so that $w$ in \eqref{tagweight} is strictly positive and bounded away from zero on the compact distance range. Let $b\ge0$ be a nonzero smooth bump compactly supported inside $I$, and let $\zeta$ be a smooth cutoff supported strictly in the inner collar, equal to one on a neighborhood of that distance range. The rough scalar is allowed to vary there. If $y_n$ is a nearest grid node to $y_*$, define
\begin{align}
 U_h(x)&=\gamma h^2 b(x)\sin^2(\pi x/h)\cos((y_n-x)/r),\notag\\
 \bar V_h(z)&=\lambda\zeta(z)\sin(z/r),&
 V_{1,2}&=\bar V_h\pm\tfrac12 U_h''.\label{tagpair}
\end{align}
Here $\gamma,\lambda>0$ are fixed sufficiently small. The product rule bounds $U_h''$ by a constant times $\gamma(1+h/r+h^2/r^2+h+h^2/r+h^2)$; $\bar V_h$ is sup-bounded by $C\lambda$. Since $h/r\to0$, choose these constants so both scalar sup caps and $\mu+V_j>0$ hold with slack uniformly. The potentials are smooth for each $h$, and their derivatives need not be uniformly bounded. All physical coefficients obey the original caps, with zero magnetic, electric and metric contrast.

The anchored primitive of $V_1-V_2$ is exactly $U_h$, since $U_h,U_h'$ vanish near zero. The sine square and its derivative vanish at every grid node; direct differentiation gives the asserted uniform primitive bounds. The scalar mean and contrast have disjoint supports, and in each signed sector $P_m=0$, $H_m=U_h$, $G=0$.

In \eqref{tagsingularity}, throughout the relevant support region $d$ lies in the inner collar. Thus $B_m(d)$ and its jets vanish there, $M_j(d,d)=1$, and $c_1'(d)+c_2'(d)=2\bar V_h'(d)=2\lambda\cos(d/r)/r$. In both worlds the temporal coefficient between $x$ and $y$ equals $m\Omega_0-q_eW_0$. Using $\overline{C_{0,m}(y)}C_{0,m}(x)=\exp(2i\int_x^y B_m)$ therefore gives
\[
 \partial_y^2\operatorname{Re}[\overline{C_{0,m}(y)}N_{m,xx}(y,x)]
 =4\cos(2d(m\Omega_0-q_eW_0))\bar V_h'(d)+O(1).
\]
All higher scattering and phase-normalization contributions are included in the uniform regular remainder. Since the support of $U_h$ lies strictly below the entire test neighborhood, differentiating \eqref{tagidentity} gives no moving-boundary terms. With $T_h$ as stated,
\begin{align}
 T_h''(y)=-\frac{4\gamma\lambda h^2}{r}\int_I
 &b(x)w(y-x)\sin^2(\pi x/h)\notag\\
 &\cdot\cos((y_n-x)/r)\cos((y-x)/r)\dd x+O(h^2).\label{tagmoment}
\end{align}
The error is bounded by $C\norm{U_h}$, with constants independent of $h,r$.

Uniformly for $|y-y_n|\le h$, replace the final cosine by $\cos((y_n-x)/r)$ and the weight by $w(y_n-x)$ at integral error $O(h/r+h)=o(1)$. The resulting integral is
\[
 \int_I b(x)w(y_n-x)\sin^2(\pi x/h)\cos^2((y_n-x)/r)\dd x
 =\tfrac14\int_I b(x)w(y_n-x)\dd x+o(1).
\]
Indeed the nonconstant terms in the trigonometric product expansion have frequencies $2\pi/h$, $2/r$, and $2\pi/h\pm2/r$, all tending in magnitude to infinity since $h/r\to0$. Integration by parts against the smoothly compact supported weight, with uniform first derivative bound, gives total error $O(h+r)$. The constant term is uniformly positive. It follows from \eqref{tagmoment} that $-T_h''(y)$ is between positive multiples of $h^2/r$ throughout the test interval. The centered difference is exactly the tent integral
\[
 \Delta_h^2 T_h(y_n)=\int_{-h}^h(h-|v|)T_h''(y_n+v)\dd v,
\]
of fixed sign there and tent mass $h^2$. This proves the claimed $h^4/r$ order; in fact the same proof applies whenever $r\to0$ and $h/r\to0$.

Finally, the diagonal terms in \eqref{tagidentity} vanish at every node for these worlds. If all samples agreed, both normalized remainders would vanish there, contradicting the nonzero centered difference at $y_n$. Thus this example specifically fails equal-record compatibility. It tests the implication from the simpler primitive conditions, not the sharp minimax order.
\end{proof}

\subsection{The remaining coupled compatibility problem}
The preceding effect is larger than $O(h^4)$ and its divided second difference at the chosen radius is of order $h^{4/3}$. This is a forcing scale, not a separation of true magnetic potentials. In particular neither the pointwise kernel obstruction nor Theorem~\ref{tagobstructionthm} rules out \eqref{tagdesired} \emph{on actual equal-data fibers}. What remains is a single precise nonlinear projected Volterra problem.

For the construction \eqref{tagpair}, or a menu-dependent replacement when considering other menus, seek real anchored primitive corrections $p_+,p_-,u,g$ with $P_m=p_m$ and $H_\pm=U_h+u\pm g/2$. Here $g$ is the full magnetic primitive difference. The physical contrasts must be recovered by
\begin{align*}
 \Delta\Omega&=(p_+'-p_-')/(2k),&
 \Delta W&=-(p_+'+p_-')/(2q_e),\\
 \Delta\chi&=-R^2g''/(4kq_e),&
 \Delta V&=U_h''+u''-q_e^2R^{-2}(\chi_1^2-\chi_2^2),
\end{align*}
with $\varphi_j=W_j-\Omega_j\chi_j$. The first primitives vanish at zero and the second primitives and their first derivatives vanish there. Choose the physical means in an explicitly admissible manner, obey both collars, independent physical jet caps, scalar cap and positivity. Then recompute all kernels at those corrected worlds. The required equations at every common node, with the matching sign, are
\begin{equation}\label{tagcoupled}
 2ip_\pm(y_i)+2[U_h(y_i)+u(y_i)\pm g(y_i)/2]
 =\mathcal R_\pm[p_+,p_-,U_h+u,g](y_i).
\end{equation}
The right side denotes the exact nonlinear comparator of the corrected worlds, not the diagnostic kernel held fixed. There are four real constraints per tag.

An upper-bound resolution would obtain \eqref{tagdesired} or another estimate giving $\norm{g''}\le Ch^2$ on actual solutions of \eqref{tagcoupled}, with the genuine rough common nuisance; the simpler primitive conditions are insufficient. A lower-bound resolution would construct exact solutions with legal physical coefficients and a magnetic contrast of larger order than $h^2$, controlling $p_m'''$, $g''''$, $u''$, the corrected kernels and every nodal equation. The scale $r\asymp h^{2/3}$ motivates such a construction but does not supply it. A stronger minimax lower would moreover have to treat every predetermined menu (or otherwise settle the infimum in \eqref{tagrisk}), not just the uniform grid. Neither route is solved here; we leave this full coupled gate for separate expert analysis. No uniform scalar modulus is added and no stronger inverse lower is claimed.

\section{Continuous records and the electric field of a boosted observer}\label{observerfield}
We return here to the complete continuous residual records with arbitrary coordinatewise sup noise $\delta$, not finite exact tags. Let $0<|q_e|\le q_{\max}$, $\epsilon=\delta/|q_e|$. In the calibrated cylinder the normal orthonormal frame includes
\[
 e_0=\partial_t+\Omega\partial_\phi,\qquad e_\phi=R^{-1}\partial_\phi,\qquad e_x=\partial_x.
\]
Write $\mathsf F=dA$ for the electromagnetic two-form, distinct from the scalar residuals $F_m$. With our sign convention the normal electric component is
\[
 E_0=\mathsf F(e_x,e_0)=\varphi'+\Omega\chi'=W'-\Omega'\chi,
 \qquad \mathsf F(e_x,e_\phi)=\chi'/R.
\]
For a known constant azimuthal boost $v$ with $|v|\le v_*<1$, let $\gamma_v=(1-v^2)^{-1/2}$ and
\[
 E_v=\mathsf F(e_x,\gamma_v(e_0+v e_\phi))=\gamma_v(E_0+v\chi'/R).
\]
These are gauge-invariant tensor components in specified metric-defined frames, not a claim about arbitrary gauge determination or field dynamics.

\begin{theorem}[Sharp continuous-record field crossover]\label{observerthm}
For the same product slack and deterministic continuous-record noise contract as Theorem~\ref{magneticmain}, the sup-loss risk for $E_v$ satisfies, uniformly over the indicated charge, noise and known constant boost ranges,
\[
 \mathcal R_{E_v}(\delta;q_e)\asymp
 \min\{1,\max(\epsilon^{1/3},|v|\epsilon^{1/4})\}.
\]
In particular the normal field has exponent $1/3$; for small positive $\epsilon$ the crossover is $|v|\asymp\epsilon^{1/12}$. There is no assertion for unknown or spatially varying boosts, nor a finite-tag field rate.
\end{theorem}
\begin{proof}
For compatible worlds Theorem~\ref{magneticmain} and its primitive estimates give $\norm{P_\Omega}\le C\delta$, $\norm{P_W}\le C\epsilon$, $\norm{H_\chi}\le C\epsilon$. For a collar-zero $C^2$ coefficient contrast $g$, the centered second difference of its first primitive $P$ divided by $r^2$ is the normalized tent average of $g'$. Its error from $g'(x)$ is at most $Cr\norm{g''}$, and its magnitude at most $4\norm P/r^2$. The centered third difference of its second primitive $H$ using the arguments $x\pm r/2,x\pm3r/2$, divided by $r^3$, is the average of $g'$ against the convolution of three normalized box kernels of width $r$. The error is at most $Cr\norm{g''}$ and the magnitude at most $8\norm H/r^3$. These identities follow by iterating the fundamental theorem of calculus for each centered first difference. Balancing $r$ with the cube or fourth root of the primitive size, respectively, and restricting it below the collar widths (with $3r/2$ below both for the third difference) yields
\[
 \norm{\Delta W'}\le C\min(1,\epsilon^{1/3}),\qquad
 \norm{\Delta\Omega'}\le C\min(1,\delta^{1/3}),\qquad
 \norm{\Delta\chi'}\le C\min(1,\epsilon^{1/4}).
\]
Inside the collars derivatives vanish; for large primitive errors use the fixed derivative caps. Exact zero errors follow by identification. The existing $\norm{\Delta\chi}\le C\min(1,\epsilon^{1/2})$ and $\delta\le q_{\max}\epsilon$ yield
\[
 \norm{\Delta E_0}\le\norm{\Delta W'}+
 \norm{\chi_1}\norm{\Delta\Omega'}+\norm{\Omega_2'}\norm{\Delta\chi}
 \le C\min(1,\epsilon^{1/3}).
\]
Since $\gamma_v$ is uniformly bounded, addition of the magnetic derivative term gives the claimed upper (sum and maximum are equivalent up to constants, and the field itself is uniformly bounded). Select any compatible physical world for the estimates.

For the lower use the symmetric legal compact bumps in the proof of Theorem~\ref{magneticmain}, now evaluating the field exactly. Fix a nonzero $b_0\in C_c^\infty(-1,1)$, a free-interior center $x_*$, fixed small $\gamma>0$, and $r\le r_0$ inside that interval. With $\Omega=\chi=V=0$, take $\varphi=\pm\gamma r^2b_0'((x-x_*)/r)$. Here $W=\varphi$, $Q_m$ is unchanged, and $P_{B_m}=O(|q_e|r^3)$ in sup norm. The full data discrepancy is $O(|q_e|r^3)$; the temporal quadratic term is retained in Lemma~\ref{complexsplit}. The field separation is $2\gamma_v\gamma r\norm{b_0''}$. Choosing $r=\min(r_0,c\epsilon^{1/3})$ makes the coordinatewise midpoint a compatible noisy observation for both worlds, giving a lower bound of order $\min(1,\epsilon^{1/3})$ uniformly in $v$.

With $\Omega=\varphi=V=0$, instead take $\chi=\pm\gamma r^2 b_0''((x-x_*)/r)$. Now $W=0$, both temporal coefficients agree, and the exact scalar contrast is $-4mq_e\chi_1/R^2$ by cancellation of the quadratic magnetic squares. Its anchored second primitive has size $O(|q_e|r^4)$, hence so does the full data discrepancy. The normal electric field vanishes and the boosted field separation is $2\gamma_v |v|\gamma r\norm{b_0'''}/R$. At $r=\min(r_0,c\epsilon^{1/4})$ this gives $c'|v|\min(1,\epsilon^{1/4})$. Both constructions use the same fixed $V=0$ within and across worlds, no approximate forward alias. Taking the maximum of the two lower bounds gives precisely the asserted saturated risk; the two pairs need not coincide. At $v=0$ only the electric lower is needed; at $\delta=0$ the risk is zero. The electromagnetic coefficients are invisible at zero charge, which is excluded from the ratio formula.
\end{proof}

\section{Interpretation and limits}
The drift multiplies a time derivative and the known ramp transfers that derivative to a step. Its two-world contrast is thereby seen in one signed spatial primitive; the ordinary scalar contrast appears in two. This is an exact finite-time nonlinear statement in the fixed frame, not just a linearized calculation. A second-jet cap on the shift converts first-primitive error into the sharp $2/3$ pointwise exponent, while the compact canceling perturbation proves that no alternate estimator using the specified noisy readouts can uniformly beat it.

For deterministic predetermined common exact tags of the charged cosine, the two temporal coefficients $\Omega,W$ retain sharp $n^{-2}$ uniform spatial recovery. The actual azimuthal and temporal potentials $\chi,\varphi$ have only the $cn^{-2}$ versus $Cn^{-4/3}$ bracket. The integrated obstruction of Theorem~\ref{tagobstructionthm} shows why the next second-order real-remainder estimate cannot follow solely from the primitive constraints, even with double nodal zeros of the common scalar primitive. It is not an equal-sample pair and has zero physical target contrast. Resolving \eqref{tagcoupled} on the actual sample fibers remains necessary for the proposed transfer or a stronger exact alias construction. Separately, continuous records yield Theorem~\ref{observerthm}, sharp for a specified known constant boost, including the normal frame.

We do not assert minimal channel count, stability for pointwise $V$ under noisy measurements, a sharp unrestricted finite-tag exponent for $\chi,\varphi$, noisy finite samples, adaptive or randomized menus, stochastic noise laws, general stationary or nonstationary metric determination, or any result for Kerr geometry or Einstein--Maxwell dynamics. The parameter is a calibrated metric shift in \eqref{metric}; the result is not an experimental realization or claim about apparatus sensitivity. The fixed geometry, boundary clock, angular orientation, shared nuisance, and complete real quadratures are essential parts of the contract. For charged measurements the fixed gauge, shared scalar potential and coherent phase calibration are further conditions. The two-signed-sector contract separates the metric and both potentials with the stated uniform moduli without a neutral reference. This is restricted to the specified temporal and azimuthal one-form and fixed gauge, not arbitrary electromagnetic components. The cited primary literature establishes relevant context, not an exhaustive priority search (in particular for older one-dimensional inverse pencil and response methods). No absolute priority claim is made.

\paragraph{Reproducibility.} The complete analytic proof is the certificate. Standalone exact symbolic diagnostics accompany the source, including the charged-mode, magnetic-mixing and readout checks. They check, among other items, the metric inverse, front and phase signs, diagonal differentiation, both tail weights, lower-axis integration by parts and signed primitive identity. They are algebraic checks rather than numerical certification of the uniform estimates. Four additional D04 diagnostics check the finite-tag angle differentiation, endpoint-inclusive integration by parts, nodal stencils, observer tensor, and the oscillatory moment and double nodal zeros of the obstruction. The moment quadrature is not a PDE computation or an equal-record certificate. No private audit materials are needed to read or compile the manuscript or run the standalone diagnostics.
\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\bibliographystyle{plain}
\bibliography{QCSR_D_Rev4}
\end{document}